\documentclass[11pt,reqno]{amsart}

\usepackage[text={160mm,240mm},centering]{geometry}            
\usepackage{amssymb,amsmath,setspace,geometry,indentfirst,changepage,inputenc,amsthm}
\usepackage{mathrsfs,amsfonts,savesym,graphicx,bm,color}

\usepackage{graphicx}
\usepackage{amssymb}
\IfFileExists{dsfont.sty}{\usepackage{dsfont}}{}

\usepackage{lscape}

\usepackage{tikz}
\usetikzlibrary{positioning}

\usepackage{float}

\usepackage[all,2cell]{xy}
\UseAllTwocells

\usepackage{amsmath,amsthm}

\usepackage[mathscr]{eucal}
\usepackage[all]{xy}
\usepackage{mathrsfs}
\usepackage{hyperref}
\usepackage{color}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem*{thm}{Main Theorem}

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{definition-lemma}[theorem]{Definition-Lemma}
\newtheorem{definition-theorem}[theorem]{Definition-Theorem}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{definition}[theorem]{Definition}

\usepackage{fancyhdr}
\allowdisplaybreaks

\hypersetup{pdftitle={Strong Monodromy Conjecture for Quasi-Ordinary Hypersurfaces},
	pdfauthor={Yifan Chen and Huaiqing Zuo},hidelinks}

\title{Strong Monodromy Conjecture for Quasi-Ordinary Hypersurfaces}

\author{Yifan Chen}
\address{
	Department of Mathematical Sciences,
	Tsinghua University,
	Beijing, 100084, P. R. China.}
\email{c-yf20@tsinghua.org.cn}

\author{Huaiqing Zuo}
\address{Department of Mathematical Sciences,
	Tsinghua University,
	Beijing, 100084, P. R. China.}
\email{hqzuo@mail.tsinghua.edu.cn}

\begin{document}

	\begin{abstract}
	We prove the strong motivic monodromy conjecture with multiplicities for quasi-ordinary hypersurface germs, allowing repeated factors and a coordinate monomial. The weighted contact tree and the coordinate monomial determine a common denominator for the naive and $\widehat\mu$-equivariant motivic zeta functions. Its exponents bound the orders of the topological poles from above and the multiplicities of the corresponding Bernstein--Sato roots from below. The proof uses twisted intersection pairings and residues on the contact tree.


	\end{abstract}

	\maketitle

	\setcounter{tocdepth}{1}
	\tableofcontents

	\section{Introduction}

	The monodromy conjecture originated in the study of Igusa's local zeta functions over $p$-adic fields, where $p$ is a prime. It predicts a monodromy eigenvalue from the location of a pole. In this paper we prove the strong motivic and topological forms with multiplicities for quasi-ordinary hypersurfaces. For each candidate pole in our list we compute an integer from the coordinate monomial and the contacts and multiplicities of the roots. It bounds the pole order of the topological zeta function from above and the multiplicity of the corresponding Bernstein--Sato root from below.

	\subsection{The conjecture and the quasi-ordinary case}

	Let $f$ be the germ at the origin of a nonzero polynomial in $n$ complex variables, with $f(0)=0$. Throughout the paper the subscript $f,0$ indicates that we work with this germ at the origin. Denef and Loeser introduced the local topological zeta function $Z^{\mathrm{top}}_{f,0}(s)$ \cite{Zeta_functions}. It is a rational function of the complex variable $s$. On an embedded log resolution, each component of the total transform contributes a possible denominator $\nu+Ns$, where $N$ is the order of vanishing of the pullback of $f$ and $\nu-1$ is the order of vanishing of the Jacobian determinant. Formula \eqref{top_def} sums the contributions of the strata over the origin. Cancellations in this sum can lower the order of a candidate pole or remove it altogether.

	All possible poles are of the form $-\alpha$ with $\alpha$ a positive rational number. If $-\alpha$ is a pole, the monodromy conjecture predicts that $\exp(-2\pi\sqrt{-1}\,\alpha)$ is an eigenvalue on the cohomology of a Milnor fiber of $f$ at a point of $f^{-1}(0)$ arbitrarily close to $0$, possibly $0$ itself. At such a point, a Milnor fiber is obtained by intersecting a sufficiently small ball about the point with $f^{-1}(t)$ for a sufficiently small nonzero complex number $t$, chosen after the ball. Transport around a positively oriented circle about $0$ in the $t$-plane induces the monodromy on its cohomology.

	The strong form uses the local Bernstein--Sato polynomial $b_{f,0}(s)$. This is the monic polynomial of least degree for which there exists a differential operator $P(s)$ satisfying
	\begin{align*}
		b_{f,0}(s)f^s=P(s)f^{s+1}.
	\end{align*}
	The coefficients of $P(s)$ are holomorphic germs at the origin and depend polynomially on $s$. Here $f^s$ is a formal symbol with the differentiation rule $\partial(f^s)=s(\partial f)f^{-1}f^s$ for each coordinate derivative $\partial$. We recall the precise setting in Section~\ref{rings}. By Kashiwara and Malgrange \cite{Vanishing_cycles,Polynomes_de_Bernstein}, a root $-\alpha$ of $b_{f,0}$ gives the eigenvalue above. The strong conjecture with multiplicities predicts that if $-\alpha$ is a pole of order $r$, then $(s+\alpha)^r$ divides $b_{f,0}(s)$. Equivalently, it asks that
	\begin{align*}
		b_{f,0}(s)Z^{\mathrm{top}}_{f,0}(s)\in\mathbb C[s].
	\end{align*}
	Here $\mathbb C[s]$ is the ring of polynomials in $s$. The equivalence holds because a rational function is a polynomial precisely when it has no finite pole. We refer to \cite{Veys25} for the different forms of the conjecture.

	We assume that there are local analytic coordinates $(x,y)=(x_1,\ldots,x_d,y)$, with $n=d+1$, in which
	\begin{equation}\label{qo_form}
		f=E(x,y)x^\gamma F(x,y),\qquad F(0,y)=y^{\deg_y F},\qquad
		\operatorname{disc}_y(F_{\mathrm{red}})=x^\delta U(x).
	\end{equation}
	Here $\mathbb C\{x\}$ denotes the ring of convergent power series in $x$ at the origin. The series $E\in\mathbb C\{x,y\}$ and $U\in\mathbb C\{x\}$ are units, so $E(0,0)U(0)\ne0$. The vectors $\gamma$ and $\delta$ belong to $\mathbb Z_{\geq0}^d$, and $x^\gamma=\prod_{i=1}^d x_i^{\gamma_i}$, with the same convention for $x^\delta$. The polynomial $F\in\mathbb C\{x\}[y]$ is monic of degree $\deg_y F$ in $y$. Its reduction $F_{\mathrm{red}}$ is the product of its distinct monic irreducible factors, each taken once. The discriminant $\operatorname{disc}_y(F_{\mathrm{red}})$ is the product of the squared differences over unordered pairs of distinct roots. We allow $F=1$ and take the discriminant to be $1$ in degrees zero and one.

	The last condition in \eqref{qo_form} is the quasi-ordinary hypothesis. In a sufficiently small neighborhood, distinct roots of $F_{\mathrm{red}}$ can meet only over the coordinate hyperplanes in the $x$-space. We impose this condition on the reduction but compute all zeta functions and the Bernstein--Sato polynomial for $f$ itself.

	Artal Bartolo, Cassou-Nogu\`es, Luengo and Melle Hern\'andez \cite{Quasi_ordinary_power_series} used Newton maps to study possibly reducible quasi-ordinary germs. They related candidate poles to monodromy eigenvalues and deduced the local Igusa monodromy conjecture for quasi-ordinary polynomials over number fields. For an irreducible quasi-ordinary hypersurface, Gonz\'alez P\'erez and Gonz\'alez Villa \cite{Motivic_Milnor_fiber} computed the two motivic series defined below from characteristic data. They explained how a Newton map can introduce a spurious splitting and showed that the two lists of candidate poles agree in their setting. Budur, Gonz\'alez-P\'erez and Gonz\'alez Villa \cite{Log_canonical_thresholds} used these candidates to compute the log canonical threshold in the irreducible case.

	Budur, Gonz\'alez Villa and Shi have informed us in a private communication that they have proved the strong monodromy conjecture for quasi-ordinary singularities without multiplicities. Our independent proof bounds the order of each topological pole by the multiplicity of the corresponding root of $b_{f,0}$. We also allow repeated factors in $f$.

	\subsection{The two local motivic zeta functions}

	The motivic construction of Denef and Loeser \cite{Motivic_Igusa_Zeta_Function,Germs_of_arcs_on_singular_varieties,Lefschetz_numbers} records orders of contact with $f=0$. For an integer $k\geq1$, a $k$-jet centered at $0$ is a truncated arc
	\begin{align*}
		X(z)=X_1z+\cdots+X_kz^k\bmod z^{k+1},\qquad X_j\in\mathbb C^n,
	\end{align*}
	where $z$ is a formal parameter. Such a jet has contact order $k$ if $f(X(z))\equiv c z^k\bmod z^{k+1}$ for some $c\in\mathbb C^\times=\mathbb C\setminus\{0\}$. This coefficient $c$ is the angular component. Write $\mathcal X_k$ for the space of all these jets and $\mathcal X_{k,1}$ for the subspace on which $c=1$.

	Replacing $z$ by $a z$ for $a\in\mathbb C^\times$ sends $c$ to $a^k c$. One can therefore normalize $c$ to $1$. The choices of $a$ differ by elements of $\mu_k=\{\xi\in\mathbb C^\times:\xi^k=1\}$. In particular, $\mu_k$ acts on $\mathcal X_{k,1}$ by $X(z)\mapsto X(\xi z)$. To record these actions for all $k$ in one ring, we use the inverse limit $\widehat\mu=\varprojlim_k\mu_k$, with maps $\mu_{k\ell}\to\mu_k$, $\xi\mapsto\xi^\ell$, for $\ell\geq1$.

	Write $[Y]$ for the class of a complex variety $Y$ in the Grothendieck ring. Classes add under decomposition into locally closed pieces and multiply under Cartesian product. Write $[Y,\mu_k]$ for the class with its specified action, viewed as a $\widehat\mu$-action via the projection to $\mu_k$. Put $\mathbb L=[\mathbb A^1_{\mathbb C}]$, the class of the affine line with trivial action. Inverting $\mathbb L$ in the ordinary and equivariant rings gives $\mathcal M^{\mathrm{naive}}$ and $\mathcal M^{\widehat\mu}$, respectively. Section~\ref{rings} specifies the equivariant relations.

	We use the terms \emph{naive motivic zeta function} and \emph{$\widehat\mu$-equivariant motivic zeta function} (cf.\ \cite[p.~144]{Campesato}). With $T$ a formal variable, Definition~\ref{jet_def} gives these two series as
	\begin{align*}
		Z^{\mathrm{naive}}_{f,0}(T)
			&=\sum_{k\geq1}\mathbb L^{-nk}[\mathcal X_k]\,T^k,\\*
		Z^{\widehat\mu}_{f,0}(T)
			&=\sum_{k\geq1}\mathbb L^{-nk}[\mathcal X_{k,1},\mu_k]\,T^k.
	\end{align*}
	The power of $T$ records the contact order. The normalization $\mathbb L^{-nk}$ is the inverse of the class of the ambient space of centered $k$-jets, which has $nk$ free coordinates. Forgetting the action in the second series still leaves the condition $c=1$, whereas the first series allows every nonzero $c$. In what follows, $\star$ stands for either $\mathrm{naive}$ or $\widehat\mu$, and $\mathcal M^\star[T]$ and $\mathcal M^\star[[T]]$ denote the rings of polynomials and formal power series in $T$ over $\mathcal M^\star$, respectively.

	\subsection{A common denominator and its exponents}

	In the jet calculation, summing a geometric series with ratio $\mathbb L^{-u}T^v$ introduces a denominator factor $1-\mathbb L^{-u}T^v$, where $u,v$ are positive integers. We call $\alpha=u/v$ its \emph{slope}. To compare two factors of the same slope, choose a positive integer $K$ divisible by both of their $T$-exponents. The geometric sum identity gives
	\begin{align*}
		(1-\mathbb L^{-u}T^v)\sum_{j=0}^{K/v-1}\mathbb L^{-uj}T^{vj}
		=1-\mathbb L^{-K\cdot\alpha}T^K.
	\end{align*}
	Thus the two denominators can be put over the same factor. Here $K\alpha$ denotes the product $K\cdot\alpha=u(K/v)$, an integer. For example, the factors with $(u,v)=(2,3)$ and $(4,6)$ both give $1-\mathbb L^{-4}T^6$ at period $K=6$.

	The sign convention is chosen so that the slope $\alpha$ corresponds to the candidate pole $s=-\alpha$. Indeed, the Hodge--Deligne polynomial used in Section~\ref{topological} sends $\mathbb L$ to an indeterminate $q$. Setting $q=e^h$ and $T=e^{-hs}$, with $h$ a parameter tending to zero, gives
	\begin{align*}
		\lim_{h\to0}\frac{1-q^{-K\alpha}T^K}{Kh}
		=\lim_{h\to0}\frac{1-e^{-Kh(s+\alpha)}}{Kh}=s+\alpha .
	\end{align*}
	The issue is how many copies of this factor are needed at a given slope.

	\smallskip
	\noindent\textit{Contact data.}
	Fix the presentation \eqref{qo_form}. By Lemma~\ref{root_exp}, there is a positive integer $D$ such that the distinct roots $\zeta$ of $F$ are convergent series in $x_1^{1/D},\ldots,x_d^{1/D}$. Write $m_\zeta$ for the multiplicity of $\zeta$ in $F$. For distinct roots $\zeta,\eta$, the difference $\zeta-\eta$ is a monomial $x^{\lambda(\zeta,\eta)}$ times a unit on this cover. The vector $\lambda(\zeta,\eta)$ of nonnegative rational exponents is their \emph{contact}.

	When $F\ne1$, start with the set of all distinct roots. For any set $V$ reached in this construction with at least two elements, let $\lambda_V$ be the componentwise minimum of the contacts in $V$. Group together the roots whose mutual contact is strictly larger than $\lambda_V$, and repeat on each group. Here a vector is strictly larger if it is at least as large in every coordinate and larger in at least one. Lemma~\ref{cluster_id} justifies the construction. The resulting sets $V$ are the vertices, or \emph{clusters}, of the contact tree. A singleton is a leaf. Every other vertex is internal, and its children are the groups just described.

	For a cluster $V$, an outside root $\eta$ has the same contact $\lambda(V,\eta)$ with every root in $V$. Define
	\begin{align*}
		m_V=\sum_{\zeta\in V}m_\zeta,\qquad
		A_V=\gamma+\sum_{\eta\notin V}m_\eta\lambda(V,\eta),\qquad
		N_V=A_V+m_V\lambda_V,
	\end{align*}
	where $N_V$ is used only at internal vertices. The mass $m_V$ counts roots with multiplicity. The vector $A_V$ records the coordinate monomial and the roots outside $V$. At the height $\lambda_V$ where $V$ splits, its own roots contribute the remaining $m_V\lambda_V$ to the exponent vector $N_V$.

	\smallskip
	\noindent\textit{Counting factors.}
	For each positive rational number $\alpha$, the integer $e_\alpha$ is the maximum of zero and the applicable entries of the table in Definition~\ref{table_def}. We describe the counts here. Subscripts $i$ denote coordinates, with $1\leq i\leq d$, and $|S|$ denotes the number of elements of a finite set $S$.
	\begin{itemize}
		\item The coordinate monomial gives the number of $i$ with $\alpha\gamma_i=1$.
		\item An internal vertex $V$ gives $|S_V(\alpha)|-\epsilon_V(\alpha)$, where
		\begin{align*}
			S_V(\alpha)=\{i:N_{V,i}>0,\ (1+\lambda_{V,i})/N_{V,i}=\alpha\}.
		\end{align*}
		The correction $\epsilon_V(\alpha)$, defined just below, accounts for a cancellation by translation at this slope.
		\item At $\alpha=1/m_V$, put $I_V=\{i:A_{V,i}=m_V\}$. A leaf gives $|I_V|+1$. An internal vertex gives this additional entry if its height increases from its parent's height in some coordinate of $I_V$. The parent of the initial cluster is assigned height zero.
	\end{itemize}
	To compute the correction, let the group $(\mu_D)^d$ act by multiplying each $x_i^{1/D}$ by a $D$-th root of unity. Elements preserving $V$ as a set permute its children. Let $b_V$ be the largest size of an orbit of children under this subgroup. Then $\epsilon_V(\alpha)=1$ precisely when both of the following conditions hold, and $\epsilon_V(\alpha)=0$ otherwise.
	\begin{enumerate}
		\item An orbit of size $b_V$ contains all the children or all but one. In the latter case the remaining child has mass different from the common mass of the children in the orbit.
		\item Some $i\in S_V(\alpha)$ satisfies $A_{V,i}=0$ and $\lambda_{V,i}=1/b_V$.
	\end{enumerate}
	This is the orbit description of the test in Definition~\ref{table_def}. Indeed, by Lemma~\ref{char}, if $b_V>1$, all orbits have size $b_V$ except for at most one fixed child. For $b_V=1$ the first condition requires exactly two children of unequal masses, in agreement with the choice of center in Section~\ref{tree}.

	Only finitely many slopes have positive entries. The common period $K_0$ of \eqref{period} is the least common multiple of the positive integers among $D\gamma_i$, $m_V$ and $DN_{V,i}$, taken over all indices for which these are defined. For $F=1$ the tree is empty, we take $D=1$, and only the coordinate data occur. In particular, $K_0\alpha$ is integral whenever $e_\alpha>0$. For the coordinate and mass slopes this follows from $\gamma_i\mid D\gamma_i$ and $m_V\mid K_0$, respectively. For a splitting slope it follows from
	\begin{align*}
		K_0\alpha=\frac{K_0}{DN_{V,i}}(D+D\lambda_{V,i}).
	\end{align*}

	Let $\mathcal A_f$ be the set of slopes with positive count and $r_f$ the sum of those counts. For any positive multiple $K$ of $K_0$, put
	\begin{align*}
		\mathcal A_f&=\{\alpha\in\mathbb Q_{>0}:e_\alpha>0\},\qquad
		r_f=\sum_{\alpha\in\mathcal A_f}e_\alpha,\\*
		\Delta_K(T)&=\prod_{\alpha\in\mathcal A_f}(1-\mathbb L^{-K\alpha}T^K)^{e_\alpha}.
	\end{align*}
	We use the same expression for $\Delta_K$ in both coefficient rings. Its degree in $T$ is $Kr_f$. The notation suppresses the dependence of the contact data on the chosen presentation of $f$.

	\phantomsection\label{main}
	\begin{thm}
		Assume \eqref{qo_form} and fix a positive multiple $K$ of $K_0$. For each $\star\in\{\mathrm{naive},\widehat\mu\}$ there is a polynomial $P_K^\star$ such that
		\begin{equation}\label{main_motivic}
			\Delta_K(T)Z^\star_{f,0}(T)=P^\star_K(T)\in\mathcal M^\star[T],\qquad
			\deg_T P^\star_K\leq Kr_f.
		\end{equation}
		Moreover,
		\begin{equation}\label{main_bern}
			\prod_{\alpha\in\mathcal A_f}(s+\alpha)^{e_\alpha}\ \mid\ b_{f,0}(s)
			\quad\text{in }\mathbb C[s].
		\end{equation}
		In particular, the local topological zeta function satisfies
		\begin{equation}\label{main_top}
			\Big(\prod_{\alpha\in\mathcal A_f}(s+\alpha)^{e_\alpha}\Big)Z^{\mathrm{top}}_{f,0}(s)
			\in\mathbb C[s],\qquad
			b_{f,0}(s)Z^{\mathrm{top}}_{f,0}(s)\in\mathbb C[s].
		\end{equation}
	\end{thm}

	In \eqref{main_motivic}, $P_K^\star$ is the numerator for the chosen period and series, and $\deg_T$ denotes degree in $T$. Since $\Delta_K(0)=1$, the polynomial $\Delta_K$ is invertible in $\mathcal M^\star[[T]]$. This is the precise sense in which it is a common denominator, even if the coefficient ring has zero divisors. We make no minimality assertion.

	In \eqref{main_bern}, the vertical bar denotes divisibility in the polynomial ring $\mathbb C[s]$. Write $\operatorname{ord}_{s=-\alpha}$ for the order of vanishing of a nonzero rational function, with a pole of order $r$ assigned order $-r$. At every pole $-\alpha$ of $Z^{\mathrm{top}}_{f,0}$, the two bounds of the {\hyperref[main]{Main Theorem}} read
	\begin{align*}
		-\operatorname{ord}_{s=-\alpha} Z^{\mathrm{top}}_{f,0}(s)
		\ \leq\ e_\alpha\ \leq\
		\operatorname{ord}_{s=-\alpha} b_{f,0}(s).
	\end{align*}
	The first inequality follows from \eqref{main_top} and the second from \eqref{main_bern}. In particular, one need not decide which candidate poles survive cancellation in order to bound the orders of the actual poles.

	\subsection{From the Bernstein--Sato polynomial to a motivic denominator}

	The Bernstein--Sato polynomial depends on $s$, while the two motivic zeta functions are series in $T$. To formulate the analogue of $b_{f,0}(s)Z^{\mathrm{top}}_{f,0}(s)\in\mathbb C[s]$ for these series, we associate a polynomial in $T$ to the factorization of $b_{f,0}$.

	By Kashiwara's theorem \cite{Kashiwara_roots}, all roots of $b_{f,0}$ are negative rational numbers. Let $\mathcal B_{f,0}$ be the set of their absolute values and let $m_f(\alpha)$ count the multiplicity of $-\alpha$, with value zero if $-\alpha$ is not a root. Thus
	\begin{align*}
		\mathcal B_{f,0}&=\{\alpha\in\mathbb Q_{>0}:b_{f,0}(-\alpha)=0\},\qquad
		m_f(\alpha)=\operatorname{ord}_{s=-\alpha}b_{f,0}(s),\\*
		b_{f,0}(s)&=\prod_{\alpha\in\mathcal B_{f,0}}(s+\alpha)^{m_f(\alpha)}.
	\end{align*}
	For the following construction we impose one extra condition on $K$. In addition to being a multiple of $K_0$, it must be divisible by the denominator of each $\alpha\in\mathcal B_{f,0}$ in lowest terms. This ensures that $K\alpha$ is integral even when $\alpha\in\mathcal B_{f,0}\setminus\mathcal A_f$.

	Replace each factor $s+\alpha$ by $1-\mathbb L^{-K\alpha}T^K$, keeping its multiplicity. We denote the resulting polynomial by
	\begin{align*}
		b^{\mathrm{mot}}_{f,0;K}(T)
		=\prod_{\alpha\in\mathcal B_{f,0}}
		(1-\mathbb L^{-K\alpha}T^K)^{m_f(\alpha)}
		\quad\text{in }\mathcal M^\star[T].
	\end{align*}
	Here $\mathrm{mot}$ denotes the replacement of linear factors and $K$ records the period. This uses the full factorization of $b_{f,0}$, with no substitution for $s$. For $\Delta_K$ we need only $\gamma$ and the weighted contact tree.

	\begin{corollary}
		If $K$ is a positive multiple of $K_0$ and $K\alpha\in\mathbb Z$ for all $\alpha\in\mathcal B_{f,0}$, then
		\begin{align*}
			b^{\mathrm{mot}}_{f,0;K}(T)Z^\star_{f,0}(T)\in\mathcal M^\star[T].
		\end{align*}
	\end{corollary}

	\begin{proof}
		By \eqref{main_bern}, $\mathcal A_f\subseteq\mathcal B_{f,0}$ and $m_f(\alpha)\geq e_\alpha$ for every $\alpha\in\mathcal B_{f,0}$, since $e_\alpha=0$ outside $\mathcal A_f$. Factoring out the copies already in $\Delta_K$ and applying \eqref{main_motivic} gives
		\begin{align*}
			b^{\mathrm{mot}}_{f,0;K}(T)Z^\star_{f,0}(T)
			=P_K^\star(T)\prod_{\alpha\in\mathcal B_{f,0}}
			(1-\mathbb L^{-K\alpha}T^K)^{m_f(\alpha)-e_\alpha}.
		\end{align*}
		Every exponent on the right is a nonnegative integer.
	\end{proof}

	\begin{example}
		For $f=x^2y^2$ at the origin of $\mathbb C^2$ and $K=2$, one has
		\begin{align*}
			\Delta_2(T)=(1-\mathbb L^{-1}T^2)^2,\qquad
			b^{\mathrm{mot}}_{f,0;2}(T)=\Delta_2(T)(1-\mathbb L^{-2}T^2)^2.
		\end{align*}
	\end{example}

	\begin{proof}[Calculation]
		Take $\gamma=2$, $F=y^2$ and $D=1$ in \eqref{qo_form}. There is a single leaf $V$ with $m_V=A_{V,1}=2$. At $\alpha=1/2$ the coordinate entry is $1$ and the leaf entry is $|I_V|+1=2$. Thus $\mathcal A_f=\{1/2\}$, $e_{1/2}=2$ and $K_0=2$, giving the displayed $\Delta_2$.

		To see both series directly, let $a,b\geq1$ be the orders of $x(z),y(z)$ and $u,v$ their nonzero leading coefficients. Then $k=2(a+b)$ and the angular component of $f$ is $(uv)^2$. Once $u,v$ are fixed, the remaining $2k-a-b$ jet coefficients contribute $\mathbb L^{-a-b}$ after normalization. In the naive case the leading pair has class $(\mathbb L-1)^2$. In the equivariant case use coordinates $(u,w)=(u,uv)$, with $w\in\mu_2$. An element $\xi\in\mu_k$ sends $(u,w)$ to $(\xi^a u,\xi^{k/2}w)$. The first coordinate contributes $\mathbb L-1$ by the affine bundle relation in Section~\ref{rings}. The second contributes $[\mu_2,\mu_2]$, the class of the two roots of unity with the multiplication action. Summing over $a,b$ gives
		\begin{align*}
			\sum_{a,b\geq1}\mathbb L^{-a-b}T^{2(a+b)}
			&=\frac{\mathbb L^{-2}T^4}{\Delta_2(T)},\\*
			Z^{\mathrm{naive}}_{f,0}(T)&=(\mathbb L-1)^2\,\frac{\mathbb L^{-2}T^4}{\Delta_2(T)},\\*
			Z^{\widehat\mu}_{f,0}(T)&=(\mathbb L-1)[\mu_2,\mu_2]\,\frac{\mathbb L^{-2}T^4}{\Delta_2(T)}.
		\end{align*}

		The identity resolves $f$. The only stratum over $0$ is a point of Euler characteristic $1$, and both axes have $N=2$ and $\nu=1$. By \eqref{top_def} and the monomial calculation in the proof of Lemma~\ref{normal_B},
		\begin{align*}
			Z^{\mathrm{top}}_{f,0}(s)=\frac{1}{(1+2s)^2},\qquad
			b_{f,0}(s)=(s+1/2)^2(s+1)^2.
		\end{align*}
		At $-1/2$ the pole order and root multiplicity equal $e_{1/2}=2$. The double root $-1$ contributes the extra factor $(1-\mathbb L^{-2}T^2)^2$ to $b^{\mathrm{mot}}_{f,0;2}$, although $Z^{\mathrm{top}}_{f,0}$ is regular there.
	\end{proof}

	\subsection{Method of proof and organization}

	The two bounds on $e_\alpha$ come from separate calculations on the same tree. Section~\ref{prelim} fixes the conventions for the zeta functions and the Bernstein equation and proves the residue formula for twisted intersection numbers on a punctured line. Section~\ref{tree} constructs the tree and gives the precise multiplicity table.

	Sections~\ref{jet_tree} and~\ref{denoms} prove \eqref{main_motivic}. For a nonempty tree, we first replace all roots by a single root of the same total mass. Splitting the clusters successively into their children then expresses each series as the initial monomial contribution plus a sum of changes in jet classes. The group of coordinatewise $D$-th roots of unity on the cover permutes the branches. Keeping track of the subgroup preserving each cluster lets us count the jets in the original coordinates. Summing over the orders of those coordinates gives geometric series. A translation in the exceptional case of Definition~\ref{table_def} lowers the required exponent by one.

	Section~\ref{splits} proves the bound at a splitting height. Rescaling the last coordinate by $x^{\lambda_V}$ contributes $x^{\lambda_V}$ to the Jacobian, while $f$ contributes the monomial $x^{N_V}$. If the height is zero on every coordinate of $S_V(\alpha)$, the monomial calculation suffices. Otherwise, for each $i\in S_V(\alpha)$ the corresponding factor in the coefficient of the Bernstein equation is
	\begin{align*}
		sN_{V,i}+1+\lambda_{V,i}=N_{V,i}(s+\alpha).
	\end{align*}
	Pairing in the rescaled coordinate annihilates the twisted exact forms in this coefficient. After regularization, the resulting linear functional can be chosen so that its value on the constant $1$ vanishes to order at most one at $-\alpha$. Lemma~\ref{exception} shows that a loss of one order is unavoidable only if the translation of Section~\ref{denoms} applies. This accounts for the same correction in the two bounds.

	Section~\ref{edges} treats the extra factor at $\alpha=1/m_V$. We take residues at the two ends of each edge of a tree obtained by projecting the contact vectors to the selected coordinates. Multiplication by conjugate residues and summation over the vertices cancel the terms involving the differential operator. If the root multiplicity were too small, division by the first nonzero Taylor coefficient of $b_{f,0}$ at $-\alpha$ would give a vanishing sum of squared absolute values of residues with positive weights. When the set of selected coordinates is nonempty, the edge corresponding to $V$ has nonzero residue, giving a contradiction. The remaining leaf case follows from the monomial calculation.

	Section~\ref{topological} completes the proof of the {\hyperref[main]{Main Theorem}}. We realize the coefficients of $Z^{\mathrm{naive}}_{f,0}$ by a specialization of the Hodge--Deligne polynomial. In the resulting rational identity, comparison of the coefficients of $h^{r_f}$ at $q=e^h$, $T=e^{-hs}$ turns the factors in $\Delta_K$ into the powers of $s+\alpha$ in \eqref{main_top}.

	\medskip
	\noindent\textbf{Declaration of generative AI use.}
	The authors used ChatGPT (OpenAI) to assist in developing and checking mathematical arguments and in preparing the English text and the \LaTeX{} source of this article. The authors take responsibility for the content of the manuscript.

	\section{Preliminaries}\label{prelim}

	\subsection{Jets and local functional equations}\label{rings}

	We work over $\mathbb C$. Write $\mathbb G_m=\mathbb A^1\setminus\{0\}$, $\mu_k=\{\xi:\xi^k=1\}$ and $\widehat\mu=\varprojlim_k\mu_k$, with transition maps $\mu_{kl}\longrightarrow\mu_k$, $\xi\mapsto\xi^l$. The class of the affine line with trivial action is denoted by $\mathbb L$. We use
	\begin{align*}
		\mathcal M^{\mathrm{naive}}=K_0(\operatorname{Var}_{\mathbb C})[\mathbb L^{-1}],
		\qquad
		\mathcal M^{\widehat\mu}=K_0^{\widehat\mu}(\operatorname{Var}_{\mathbb C})[\mathbb L^{-1}].
	\end{align*}
	Here $K_0(\operatorname{Var}_{\mathbb C})$ denotes the Grothendieck ring, whereas the integer $K_0$ in \eqref{period} is a common period. In the first ring $[X]=[Y]+[X\setminus Y]$ for $Y$ closed in $X$, and multiplication is induced by the product of varieties. In the second ring the actions factor through some $\mu_k$, every orbit lies in an affine open, the scissor relation is imposed for invariant subvarieties, and products have the diagonal action. An affine bundle of rank $a$ with an affine lift of the action has class $\mathbb L^a$ times the class of its base. Actions are identified after pullback to a common finite quotient of $\widehat\mu$. We use these relations piecewise for constructible sets. In particular a torus factor with diagonal scaling contributes $(\mathbb L-1)^a$ in dimension $a$, by removing the coordinate hyperplanes. No completion is taken.

	\begin{definition}\label{jet_def}
		For $k\geq1$ let $J_k=(\mathbb C^n)^k$, $X(z)=\sum_{j=1}^k X_jz^j$ and $g_\xi(X_j)=\xi^jX_j$ for $\xi\in\mu_k$. For a series $H$, $\operatorname{ord} H$ is its lowest exponent with nonzero coefficient and $\operatorname{ac} H$ is that coefficient. Set $\operatorname{ord}0=+\infty$. Put
		\begin{align*}
			\mathcal X_k&=\{X\in J_k:\operatorname{ord}f(X(z))=k\},\\
			\mathcal X_{k,1}&=\{X\in J_k:f(X(z))\equiv z^k\bmod z^{k+1}\},\\
			c_k^{\mathrm{naive}}&=\mathbb L^{-nk}[\mathcal X_k],\qquad
			c_k^{\widehat\mu}=\mathbb L^{-nk}[\mathcal X_{k,1},\mu_k],\qquad
			Z^\star_{f,0}(T)=\sum_{k\geq 1}c_k^\star T^k .
		\end{align*}
		We call $Z^{\mathrm{naive}}_{f,0}$ the naive motivic zeta function and $Z^{\widehat\mu}_{f,0}$ the $\widehat\mu$-equivariant motivic zeta function. In the latter, $\xi\in\mu_k$ acts on $\mathcal X_{k,1}$ by $g_\xi$, cf.\ \cite{Lefschetz_numbers}. A convergent coordinate change induces an equivariant polynomial isomorphism of $k$-jets by substitution modulo $z^{k+1}$. A unit $E$ multiplies the leading coefficient by $E(0)$. Rescaling $z$ by a $k$-th root of $E(0)^{-1}$ therefore identifies the two unit fibers.
	\end{definition}

	For comparison, let $\pi:Y\to\mathbb A^n$ be an embedded log resolution, proper birational, with $Y$ smooth, an isomorphism off $f^{-1}(0)$ and with simple normal crossings support $\bigcup_{i\in J}E_i$ of the total transform. Put
	\begin{align*}
		N_i&=\operatorname{ord}_{E_i}(f\circ\pi),\qquad
		\nu_i=1+\operatorname{ord}_{E_i}\det d\pi,\\
		Y_I&=\pi^{-1}(0)\cap\Big(\big(\bigcap_{i\in I}E_i\big)\setminus\bigcup_{j\notin I}E_j\Big).
	\end{align*}
	The normalization of the local topological zeta function \cite{Zeta_functions} is
	\begin{equation}\label{top_def}
		Z^{\mathrm{top}}_{f,0}(s)=\sum_{\emptyset\neq I\subseteq J}\chi_c(Y_I)
		\prod_{i\in I}\frac{1}{\nu_i+N_i s},
	\end{equation}
	where $\chi_c$ denotes the Euler characteristic with compact supports.

	Let $\mathcal O_0$ be the ring of convergent germs at $0$, and $\mathcal D_0$ its ring of differential operators with holomorphic coefficients. On $\mathcal O_0[f^{-1},s]f^s$ the action is
	\begin{align*}
		\partial_i(H f^s)=(\partial_i H+sH\partial_i f/f)f^s .
	\end{align*}
	The local Bernstein--Sato polynomial $b_{f,0}(s)$ is the monic generator of the ideal of $B\in\mathbb C[s]$ satisfying
	\begin{equation}\label{BS}
		B(s)f^s=P(s)f^{s+1},\qquad P(s)\in\mathcal D_0[s].
	\end{equation}
	The ideal is nonzero by Bernstein's existence theorem \cite{Bernstein}, applied first to the polynomial and then restricted to the local ring. The chain rule transports \eqref{BS} under analytic coordinate changes. For a unit $E$, the operator for $Ef$ is
	\begin{align*}
		E^s P(s) E^{-s}\circ E^{-1},\qquad
		E^s\partial_i E^{-s}=\partial_i-s\,\partial_i E/E .
	\end{align*}
	Applying the same formula to $E^{-1}$ proves equality of the ideals. An equation at $0$ holds on a sufficiently small neighborhood, since after clearing powers of $f$ it consists of finitely many identities of holomorphic functions. We shall use this fact at nearby points.

	\subsection{A residue formula on a punctured line}

	The angular functional in Section~\ref{splits} pairs a rational form, possibly with higher poles, with a logarithmic form. We give the residue calculation on a curve. For a general localization formula for logarithmic intersection numbers, see \cite{Localization_formulas}.

	Let $U=\mathbb P^1\setminus D_0$ with $D_0$ finite and nonempty. Let $\theta$ be a rational one-form with at most simple poles, all in $D_0$. Write
	\begin{align*}
		\nabla_\pm=d\pm\theta\wedge,\qquad
		H_\pm=\mathbb H^1(U,\Omega_U^\bullet,\nabla_\pm).
	\end{align*}
	We take analytic hypercohomology. The local solutions of $\nabla_\pm u=0$ form dual rank-one local systems. Indeed, on a simply connected disk with $d\phi=\theta$, multiplication by $e^{\pm\phi}$ identifies the complexes with the ordinary de Rham complex. Thus the holomorphic and smooth complexes resolve the same local systems. Write $\mathcal L_\pm=\ker(\nabla_\pm|_{\mathcal O_U})$ and $H^1_{c,\pm}=H^1_c(U,\mathcal L_\pm)$. The smooth resolution computes these groups by the complex of compactly supported smooth forms with differential $\nabla_\pm$.

	\begin{lemma}\label{curve}
		Suppose $\rho_a=\operatorname{Res}_a\theta\notin\mathbb Z$ for $a\in D_0$. The natural map $H^1_{c,+}\to H_+$ is an isomorphism. For rational one-forms $\omega,\eta$ regular on $U$, the pairing of their classes in $H_+$ and $H_-$ satisfies
		\begin{align*}
			\langle\omega,\eta\rangle_\theta
			=\frac{1}{2\pi\sqrt{-1}}\int_U\omega_c\wedge\eta
			=\sum_{a\in D_0}\operatorname{Res}_a(F_a\eta),
		\end{align*}
		where $\omega_c$ is a compact representative of the positive class and $\nabla_+F_a=\omega$ meromorphically at $a$. The right hand side is rational in any parameters occurring rationally in $\omega,\eta,\theta$.
	\end{lemma}

	\begin{proof}
		Let $M$ be the complement of disjoint open disks about the punctures. Each boundary circle has cochain differential $e^{-2\pi\sqrt{-1}\rho_a}-1$ for $\mathcal L_+$, which is invertible. Thus $H^j(\partial M,\mathcal L_+)=0$ for $j=0,1$. Excision on the collars and the exact sequence of the pair give
		\begin{align*}
			H^1_{c,+}\simeq H^1(M,\partial M;\mathcal L_+)
			\xrightarrow{\ \sim\ } H^1(M,\mathcal L_+)\simeq H_+ .
		\end{align*} In a parameter $w$ at $a$ write $\theta=\rho_a\,d\log w+d\log B$, $B(0)=1$. If $B\omega=(\sum_j u_j w^j)d\log w$, then
		\begin{align*}
			F_a=B^{-1}\sum_j\frac{u_j}{j+\rho_a}w^j,\qquad
			(w\partial_w+\rho_a)(BF_a)=\sum_j u_jw^j .
		\end{align*}
		The series converges on a smaller disk and has a finite principal part. The homogeneous equation has only the zero meromorphic solution since $j+\rho_a\neq 0$ for every integer $j$. Take disjoint cutoffs $\chi_a$ equal to $1$ near $a$ and zero outside the disks. Then $\omega_c=\omega-\nabla_+\sum_a\chi_a F_a$ has compact support. Since $\omega\wedge\eta=0$ and $\nabla_-\eta=0$, on the truncated surface we have
		\begin{align*}
			\omega_c\wedge\eta=-\sum_a d(\chi_a F_a\eta).
		\end{align*}
		The inner boundaries are clockwise. Stokes' formula gives the stated sum of residues. Replacing either representative by a cohomologous one leaves the integral unchanged, since
		\begin{align*}
			\nabla_+\beta\wedge\eta=d(\beta\eta),\qquad
			\omega_c\wedge\nabla_-\psi=-d(\omega_c\psi)
		\end{align*}
		for a compactly supported smooth function $\beta$ and a smooth function $\psi$. Each residue involves only finitely many coefficients of $F_a$. They are rational in the parameters by the recursion $B'=B(\theta/dw-\rho_a/w)$. When poles move one may first split their equations over a finite Galois extension. The sum over all poles is invariant under that extension's Galois group.
	\end{proof}

	When $\theta$ depends on a parameter, we compute the pairing for nonresonant values and use the resulting rational function of the parameter.

	\section{The contact tree and its multiplicity table}\label{tree}

	\subsection{Roots, heights and masses}

	We construct the tree of contacts of the roots of the monic polynomial $F$ in \eqref{qo_form}, keeping their multiplicities throughout, cf.\ \cite{Tree_model}. We use the componentwise order on rational vectors, with $\beta>\beta'$ meaning $\beta\geq\beta'$ and $\beta\ne\beta'$. Scalar products are written $\beta a=\sum_i\beta_i a_i$, and $|a|=\sum_i a_i$ for $a\geq 0$.

	\begin{lemma}\label{root_exp}
		For some positive integer $D$, on the cover $x_i=X_i^D$ one has
		\begin{equation}\label{roots}
			F=\prod_{\zeta\in\mathcal R}(y-\zeta)^{m_\zeta},\qquad
			\zeta-\eta=x^{\lambda(\zeta,\eta)}U_{\zeta,\eta}(X)\quad(\zeta\ne\eta).
		\end{equation}
		Here $\mathcal R$ consists of distinct convergent series in $X$ vanishing at the origin, $m_\zeta\in\mathbb Z_{>0}$, $x^\beta=X^{D\beta}$, $\lambda(\zeta,\eta)\in D^{-1}\mathbb Z_{\geq 0}^d\setminus\{0\}$ and $U_{\zeta,\eta}(0)\ne0$. The group $G=(\mu_D)^d$ acts by coordinatewise multiplication on $X$ and permutes the roots preserving their multiplicities.
	\end{lemma}

	\begin{proof}
		On a small product of punctured disks the discriminant of $F_{\mathrm{red}}$ is nonzero. The implicit function theorem and monicity give a finite covering by the simple roots. The multiplicity of a root of $F$ is locally constant since it is the integral of $(2\pi\sqrt{-1})^{-1}F_y/F$ around a small circle enclosing just that root. The fundamental group is $\mathbb Z^d$. A common multiple $D$ of the orders of the coordinate permutations kills the monodromy. For $F=y^a+\sum_{j<a}F_jy^j$ the bound $|\zeta|\leq 1+\max_j|F_j|$ gives a bounded extension across each omitted coordinate by removability. At the origin all roots vanish. The product of the squared differences is $X^{D\delta}$ times a unit. Dividing each difference by its maximal coordinate monomial leaves a product of units, so every remaining factor is a unit. This proves \eqref{roots}. For $F=1$ the root set is empty and one can take $D=1$.
	\end{proof}

	\begin{definition}\label{clusters}
		Start with $V=\mathcal R$ if nonempty. A singleton is a leaf. At a nonsingleton $V$ define its height $\lambda_V$ to be the minimum of the contacts of distinct roots in $V$. Its children are the classes of the relation
		\begin{align*}
			\zeta\sim\eta\quad\Longleftrightarrow\quad
			\zeta=\eta\quad\text{or}\quad\lambda(\zeta,\eta)>\lambda_V .
		\end{align*}
		Iterate this rule. The resulting subsets are called clusters. Let $P(V)$ be the parent, with a virtual parent $o$ of the root, $\lambda_o=0$ and $N_o=\gamma$. For $\eta\notin V$ write $\lambda(V,\eta)=\lambda(\zeta,\eta)$ for $\zeta\in V$. Define
		\begin{equation}\label{mass}
			m_V=\sum_{\zeta\in V}m_\zeta,\qquad
			A_V=\gamma+\sum_{\eta\notin V}m_\eta\lambda(V,\eta),\qquad
			N_V=A_V+m_V\lambda_V
		\end{equation}
		with $N_V$ defined only at internal vertices.
	\end{definition}

	\begin{lemma}\label{cluster_id}
		Definition~\ref{clusters} is well defined. For a child $C$ of $V$ one has
		\begin{equation}\label{recur}
			A_C=A_V+(m_V-m_C)\lambda_V,\quad A_C+m_C\lambda_V=N_V,\quad
			N_V=N_{P(V)}+m_V(\lambda_V-\lambda_{P(V)}).
		\end{equation}
	\end{lemma}

	\begin{proof}
		Fix $\xi\in V$. If two contacts with $\xi$ were incomparable, the difference of the two corresponding differences would have two incomparable minimal monomials, contrary to \eqref{roots}. Thus for $|V|\geq2$ the contacts with $\xi$ have a minimum $\lambda$. All differences in $V$ are divisible by $x^\lambda$. Equality of the constant terms of $(\zeta-\xi)/x^\lambda$ is exactly the displayed equivalence relation. A root outside $V$ separates from every root of $V$ at their common splitting ancestor. This proves independence of $\zeta$. The new outside roots for $C$ are the roots in $V\setminus C$, of total mass $m_V-m_C$ and contact $\lambda_V$. Substitution into \eqref{mass} gives all three formulas.
	\end{proof}

	\subsection{Characters and centers}

	For $\beta\in D^{-1}\mathbb Z^d$ write $\chi_\beta(\xi)=\prod_i\xi_i^{D\beta_i}$, so that $\xi(x^\beta)=\chi_\beta(\xi)x^\beta$. Put
	\begin{align*}
		H_V&=\{\xi\in G:\xi V=V\},&
		M_V&=\{\beta\in D^{-1}\mathbb Z^d:\chi_\beta|_{H_V}=1\},\\*
		J_V&=\operatorname{supp}\gamma\cup\operatorname{supp}\lambda_V,&
		b_V&=|\chi_{\lambda_V}(H_V)|=\min\{b>0:b\lambda_V\in M_V,\ b\in\mathbb Z\}.
	\end{align*}
	The second row concerns internal vertices. Here $\operatorname{supp}\beta=\{i:\beta_i\ne0\}$ and $J_o=\operatorname{supp}\gamma$. Write $M_V(J)=M_V\cap\mathbb Q^J$ by extending vectors by zero.

	Let $\bar\zeta_V=m_V^{-1}\sum_{\zeta\in V}m_\zeta\zeta$. Use $\kappa_V=\bar\zeta_V$ as center, with one convention. If $b_V=1$ and $V$ has exactly two children, use the barycenter of the child of smaller mass, choosing either in case of equality. Make the choice on one representative of each orbit and transport it by $G$. In particular $\kappa_{\{\zeta\}}=\zeta$. For each child write
	\begin{align*}
		\kappa_C-\kappa_V=x^{\lambda_V}(c_C+R_C),\qquad R_C(0)=0 .
	\end{align*}
	A child is called zero if $c_C=0$. Denote its mass by $p_V$, putting $p_V=0$ when it is absent.

	\begin{lemma}\label{char}
		The constants $c_C$ are distinct. Every orbit of nonzero children under $H_V$ has size $b_V$ and constant mass on the orbit. For every $V$, the center $\kappa_V$ is fixed by $H_V$. Moreover,
		\begin{equation}\label{lattice}
			\begin{aligned}
				M_C&=\begin{cases} M_V,& c_C=0,\\ M_V+\mathbb Z\lambda_V,&c_C\neq0,\end{cases}
				& A_C&\in M_C,\\
				M_V&=M_V(J_{P(V)})\oplus\mathbb Z^{J_{P(V)}^c},
				&\operatorname{supp} A_V&\subseteq J_{P(V)}.
			\end{aligned}
		\end{equation}
		For an internal vertex $V$ and $i\in J_V$ one has $N_{V,i}\geq1$, and $N_{V,i}=0$ for $i\notin J_V$.
	\end{lemma}

	\begin{proof}
		Any two barycenters within one child agree modulo $x^{\lambda_V}$ times the maximal ideal on the cover. Distinct children have different coefficients at $x^{\lambda_V}$ by Lemma~\ref{cluster_id}. With the full barycenter as origin these coefficients are multiplied by $\chi_{\lambda_V}$ under $H_V$. If $b_V=1$ each child is stable, which justifies the alternative choice of center and the same transformation rule. For a nonzero child, $H_C=\ker(\chi_{\lambda_V}|_{H_V})$. Every character of $H_V$ trivial on $H_C$ is a power of $\chi_{\lambda_V}|_{H_V}$, since its quotient is cyclic. For a zero child $H_C=H_V$. This proves the lattice identities for children. In the zero case $m_V-p_V$ is a multiple of $b_V$. Hence \eqref{recur} gives $A_C\in M_C$ in both cases by induction from $M_{\mathcal R}=\mathbb Z^d$, $A_{\mathcal R}=\gamma$. At each step the new generator is supported on $J_V$, giving the direct sum and support in \eqref{lattice}.

		By \eqref{recur} the $N_{V,i}$ are nondecreasing on a path. If $\gamma_i=0$ and $\lambda_{V,i}$ first becomes positive at $V$, then $b_V\lambda_{V,i}$ is a positive integer by \eqref{lattice}. At least one orbit is nonzero, so $m_V\geq b_V$ and $N_{V,i}\geq m_V/b_V\geq1$. The remaining assertions follow from \eqref{mass}.
	\end{proof}

	\begin{definition}\label{table_def}
		For $\alpha\in\mathbb Q_{>0}$ put
		\begin{align*}
			S_V(\alpha)&=\{i:N_{V,i}>0,\ 1+\lambda_{V,i}=\alpha N_{V,i}\}
			\quad(V\text{ internal}),\\
			I_V&=\{i:A_{V,i}=m_V\}\quad(V\text{ arbitrary}).
		\end{align*}
		For an internal vertex $V$, define $\epsilon_V(\alpha)=1$ if the following two conditions hold, and set it equal to zero otherwise.
		\begin{enumerate}
			\item There is just one orbit of nonzero children, of individual mass $q$, and $p=p_V\ne q$.
			\item For some $i\in S_V(\alpha)$, $A_{V,i}=0$ and $\lambda_{V,i}=1/b_V$.
		\end{enumerate}
		In this case $m_V=p+b_Vq$ and $\alpha=(b_V+1)/m_V$. Let $e_\alpha$ be the maximum of zero and all applicable entries below.
		\begin{center}
		\begin{tabular}{ll}
			\hline
			Condition & Entry\\ \hline
			Coordinate factor & $\#\{i:\alpha\gamma_i=1\}$\\
			$V$ internal & $|S_V(\alpha)|-\epsilon_V(\alpha)$\\
			$V$ internal, $\alpha m_V=1$, and
			$\lambda_{V,i}>\lambda_{P(V),i}$ for some $i\in I_V$ & $|I_V|+1$\\
			$V$ a leaf, $\alpha m_V=1$ & $|I_V|+1$\\ \hline
		\end{tabular}
		\end{center}
		Take $K_0$ to be the least common multiple of the positive integers in
		\begin{equation}\label{period}
			\{D\gamma_i\}_i\ \cup\ \{m_V\}_V\ \cup\
			\{DN_{V,i}:V\text{ internal},\ 1\leq i\leq d\}.
		\end{equation}
		The least common multiple of an empty set is $1$. If $F=1$, only the coordinate row and the integers $D\gamma_i$ occur. The table is finite, and a positive entry requires
		\begin{align*}
			\alpha\in \{1/\gamma_i:\gamma_i>0\}
			\ \cup\ \{(1+\lambda_{V,i})/N_{V,i}:V\text{ internal},\ i\in J_V\}
			\ \cup\ \{1/m_V:V\text{ a cluster}\}.
		\end{align*}
		For the middle set, $K_0\alpha=(K_0/(DN_{V,i}))(D+D\lambda_{V,i})$ is integral. The other two cases follow from $\gamma_i\mid D\gamma_i$ and $m_V\mid K_0$.
	\end{definition}

	\section{Equivariant jet classes from the contact tree}\label{jet_tree}

	\subsection{Replacing a cluster by its children}

	Replace $E$ by $c=E(0,0)$, which preserves both the order and the leading coefficient on centered arcs. Assume first that $\mathcal R\neq\emptyset$. Start with $cx^\gamma(y-\kappa_{\mathcal R})^{m_{\mathcal R}}$. In an order in which parents precede children, replace simultaneously at the vertices in one $G$-orbit
	\begin{align*}
		(y-\kappa_V)^{m_V}\quad\longmapsto\quad\prod_{C\text{ child of }V}(y-\kappa_C)^{m_C}.
	\end{align*}
	Each intermediate product is $G$-invariant, hence belongs to $\mathbb C\{x\}[y]$. Write $\Delta_V^\star$ for the new series minus the old one. Translation by the invariant center $\kappa_{\mathcal R}$ is an automorphism on jets. We obtain the telescoping identity
	\begin{equation}\label{telescope}
		Z^\star_{f,0}=Z^\star_{cx^\gamma y^{m_{\mathcal R}},0}
		+\sum_{V\ \mathrm{internal}\bmod G}\Delta_V^\star .
	\end{equation}

	Fix one internal vertex and abbreviate
	\begin{align*}
		J=J_V,\quad r=|J|,\quad M=M_V(J),\quad \lambda=\lambda_V,\\
		A=A_V,\quad m=m_V,\quad N=N_V,\quad b=b_V,\quad p=p_V.
	\end{align*}
	For a lattice $M$ write $T_M=\operatorname{Hom}(M,\mathbb C^\times)$, $\rho^\beta=\rho(\beta)$ and $M^\vee=\{a:\beta a\in\mathbb Z\text{ for all }\beta\in M\}$ in its dual real space. In our coordinates $M^\vee\subseteq\mathbb Z^J$. We use $e_i$ for the coordinate vectors, $t$ for the arc parameter and $v=\operatorname{ord}_t$. A vector supported on $J$ is identified with its restriction to $J$. We call $J$ the set of active coordinates.

	To evaluate a fractional monomial on an arc, write $x_i=t^{a_i}u_i(t)$ with $u_i(0)\neq0$ and choose $D$-th roots of the units. For $\beta\in M$ this gives the leading factor $\rho^\beta=\prod_{i\in J}u_i(0)^{\beta_i}$. We call $\rho\in T_M$ a marking. Before imposing the order conditions we may extend it to $D^{-1}\mathbb Z^J$ to evaluate monomials outside $M$.

	\begin{lemma}\label{mark}
		To compute $[T^k]\Delta_V^\star$ it suffices to consider
		\begin{align*}
			a\in M^\vee\cap\mathbb Z_{>0}^J,\quad Na\leq k,\quad h=\lambda a,\quad
			Y=y-\kappa_V,\quad vY\geq h .
		\end{align*}
		Use a marking $\rho\in T_M$ with $\rho^{e_i}=\operatorname{ac}x_i$ and $a_i=vx_i$ for $i\in J$. After extending the base jets to order $2k$, each point of the union of the relevant regions has exactly one admissible marking for the chosen representative. In computing the two classes one may use respectively
		\begin{equation}\label{local_models}
			c_*\;x^A Y^m,\qquad c_*\;x^A\prod_C(Y-c_C x^\lambda)^{m_C},
		\end{equation}
		where $c_*\ne0$ is independent of $a$. A nonzero child $C$ matches if $vY=h$ and $\operatorname{ac}Y=c_C\widetilde\rho^\lambda$ for a lift $\widetilde\rho$ of the marking. A zero child matches if $vY>h$. The second model uses a translation on each matching locus.
	\end{lemma}

	\begin{proof}
		First extend a jet to an arc with every base coordinate nonzero as a series and choose $D$-th roots in $\mathbb C[[t^{1/D}]]$. If $vY<h$, then $v(\kappa_C-\kappa_V)\ge h>vY$ for each child $C$. Hence $y-\kappa_C$ and $Y$ have the same initial term. If $vY\geq h$, an outside cluster separates at a strict ancestor $P$ of $V$. Its center differs from $\kappa_V$ by $x^{\lambda_P}$ times a unit. Since $\lambda_P a<\lambda a$ on positive orders, the leading term of the outside product, including $cx^\gamma$, is
		\begin{align*}
			c_*\,t^{Aa}\rho^A,\qquad
			A=\gamma+\sum_{\eta\notin V}m_\eta\lambda(V,\eta)\in M .
		\end{align*}
		Indeed, an outside cluster contributes the contact monomial of its separation from $V$, raised to its mass. Each remaining unit contributes its nonzero constant term. Two distinct conjugates of $V$ have disjoint regions for the same reason. Both orders in the region are at least $Na$. Lemma~\ref{char} gives $1\leq a_i\leq k$ on $J$ whenever $Na\leq k$. If an active coordinate vanishes through order $k$, the region cannot contribute to the difference.

		For this paragraph extend $a$ to all coordinates by setting $a_i=vx_i$ also for $i\notin J$. Under $t^{1/D}\mapsto e^{2\pi\sqrt{-1}/D}t^{1/D}$ the coordinate lifts are scaled by $\sigma_a=(e^{2\pi\sqrt{-1}a_i/D})_i$. This change fixes the original arc and preserves its valuation. Disjointness forces this element to fix $V$. As $M_V/\mathbb Z^d$ is the character group of $G/H_V$, character duality and \eqref{lattice} give
		\begin{align*}
			\sigma_a\in H_V
			\ \Longleftrightarrow\ e^{2\pi\sqrt{-1}\beta a}=1\ \text{for all }\beta\in M_V
			\ \Longleftrightarrow\ a|_J\in M^\vee.
		\end{align*}
		Since $\kappa_V$ is fixed by $H_V$, each of its monomials has exponent in $M_V$. Hence it evaluates to an integral power series in $t$. We now restrict $a$ to $J$ again. The possible markings constitute a torsor under
		\begin{align*}
			\ker(T_M\to T_{\mathbb Z^J})=\operatorname{Hom}(M/\mathbb Z^J,\mathbb C^\times)
			\simeq G/H_V .
		\end{align*}
		Changing the marking corresponds to changing the conjugate. The disjointness of the regions for the conjugates implies that each point of their union has precisely one marking for which $v(y-\kappa_V)\geq h$.

		To carry this argument out on varieties, first pull back both entire jet conditions to base jets of length $2k$, leaving $y$ of length $k$. This is an equivariant affine bundle of rank $dk$ and we multiply by $\mathbb L^{-dk}$. Write $x_i=t^{a_i}\rho^{e_i}(1+\varepsilon_i(t))$, $\varepsilon_i(0)=0$, for $i\in J$. A monomial in $\kappa_V$ is evaluated by
		\begin{align*}
			x^\beta=t^{\beta_J a}\rho^{\beta_J}
			\prod_{i\in J}(1+\varepsilon_i(t))^{\beta_i}
			\prod_{i\notin J}x_i^{\beta_i}.
		\end{align*}
		The last exponents are integers by \eqref{lattice}. Truncation to order $k$ only needs base coefficients through $a_i+k\leq 2k$. Since all base coordinates vanish at zero, only finitely many monomials enter, and the binomial expansions truncate. Translation to $Y$ is algebraic on these strata. Forgetting the marking is a constructible bijection. Over $\mathbb C$ such a bijection is piecewise an isomorphism. Indeed, stratify its graph into morphisms, restrict to dense opens on which the unique dominant component is birational by separability and generic injectivity, and induct on the dimension of the complement. The inverse is equivariant by uniqueness. Refining the partition by all translates under the finite group and grouping the pieces in each orbit gives an equivariant piecewise isomorphism. Substitution of $e^{2\pi\sqrt{-1}/k}t$ for $t$ in the monomial expansion gives the action
		\begin{align*}
			\rho^\beta\longmapsto e^{2\pi\sqrt{-1}\beta a/k}\rho^\beta,\qquad
			Y_j\longmapsto e^{2\pi\sqrt{-1}j/k}Y_j .
		\end{align*}

		If $vY=h$ and the leading term matches a nonzero child, then $h\in\mathbb Z$. Fix a representative $C$ of the matching orbit. Put $w=\operatorname{ac}Y$. An extension $\widetilde\rho$ of $\rho$ to $M_C(J)=M+\mathbb Z\lambda$ is specified by the value of $\widetilde\rho^\lambda$, whose $b$-th power must equal $\rho^{b\lambda}$. Thus the orbit matches precisely when
		\begin{align*}
			w^b=c_C^b\rho^{b\lambda}.
		\end{align*}
		On this locus $\widetilde\rho^\lambda=w/c_C$ selects exactly one extension. This selection is equivariant since $h=\lambda a$ is the weight of $w$. If $vY>h$ and there is a zero child, its lattice is unchanged. In both cases $a\in M_C(J)^\vee$, and the translation
		\begin{align*}
			Y\longmapsto Y-(\kappa_C-\kappa_V-c_Cx^\lambda)
		\end{align*}
		subtracts a series of order $>h$. Indeed, putting $\widetilde Y=Y-(\kappa_C-\kappa_V-c_Cx^\lambda)$ gives
		\begin{align*}
			y-\kappa_C=\widetilde Y-c_Cx^\lambda,\qquad
			v(y-\kappa_{C'})=h \quad(C'\ne C)
		\end{align*}
		by the distinctness of the $c_{C'}$. The leading terms for $C'\ne C$ are unchanged. Both the translation and its inverse commute with rotation by the monomial expansion above. When $c_C=0$ the term $c_Cx^\lambda$ is omitted. With no match, all the initial terms already agree with \eqref{local_models}. This proves the claim for the unrestricted leading coefficient and for the fiber at $1$.
	\end{proof}

	\subsection{Angular classes}

	Let $L$ be an indeterminate and $R_0=\mathbb Z[L,L^{-1}]$. We keep angular classes as formal basis elements of a free $R_0$-module. For a nonzero vector $B$ in a lattice $\Lambda$, put $g_\Lambda(B)=\max\{g\in\mathbb Z_{>0}:B\in g\Lambda\}$. Use symbols $U_g$ with images
	\begin{align*}
		U_g^{\mathrm{naive}}=\mathbb L-1,\qquad
		U_g^{\widehat\mu}=[\mu_g,\mu_g],\qquad L\longmapsto\mathbb L ,
	\end{align*}
	where the action is multiplication. In all formulas a phase is the leading coefficient as a function of the nonzero leading coordinates. Its two classes refer to its nonzero locus and its fiber at $1$ with rotation, respectively.

	\begin{lemma}\label{angular}
		On a torus of rank $a_0$ with character lattice $\Lambda$, let $\mu_k$ act by $\rho^\beta\mapsto\xi^{\beta a}\rho^\beta$ for $\xi\in\mu_k$, $a\in\Lambda^\vee$. If $Ba=k$, the two classes of the phase $c_*\rho^B$ are the images of
		\begin{align*}
			(L-1)^{a_0-1}U_{g_\Lambda(B)}.
		\end{align*}
		For $vY=h\in\mathbb Z$ with no match, write $w=\operatorname{ac}Y$ and $k=Na$. The phase on $T_M\times\mathbb G_m$ is
		\begin{align*}
			\Psi=c_*\rho^A w^p\prod_O(w^b-c_O^b\rho^{b\lambda})^{q_O},
		\end{align*}
		where $O$ runs through the nonzero child orbits, $q_O$ is the mass of one child and $c_O$ one of its coefficients. Both classes are independent of the orders $a,k$. They have the form
		\begin{equation}\label{ang_classes}
			(\mathbb L-1)^r[Y_V],\qquad
			(\mathbb L-1)^{r-1}[\mathcal K_V,\mu_{n_V}],\qquad
			\mathcal K_V=\{(X,R)\in Y_V\times\mathbb G_m:R^{n_V}F_V(X)=1\}
		\end{equation}
		for a punctured torus $Y_V$, an invertible function $F_V$ and $n_V\geq1$. The group scales $R$.
	\end{lemma}

	\begin{proof}
		In the monomial case extend $B/g_\Lambda(B)$ to a basis. The first coordinate on the unit fiber has $g_\Lambda(B)$ possible values and is rotated by $e^{2\pi\sqrt{-1}/g_\Lambda(B)}$. The other coordinates contribute free torus factors by the affine bundle relation. The nonzero locus is the entire torus.

		For the second phase the coefficients in the orbit of $c_O$ are $\xi c_O$ for $\xi\in\mu_b$. Thus each orbit contributes $(w^b-c_O^b\rho^{b\lambda})^{q_O}$. In $\Lambda=M\oplus\mathbb Z$ the character $X=\rho^{-b\lambda}w^b$ is primitive. Divisibility by $a_1>1$ would give $a_1\mid b$ and $(b/a_1)\lambda\in M$, contrary to minimality of $b$. The character $\rho^Aw^m$ is independent of $X$, since its pairing with $(a,h)$ is $Na=k>0$ whereas that of $X$ is zero. In $\Lambda/\mathbb ZX$ take the content $n_V$ of the image of $(A,m)$ and lift its primitive direction to a character $R$. Then for some $l\in\mathbb Z$,
		\begin{align*}
			\rho^A w^m=R^{n_V}X^l,\qquad
			\Psi=R^{n_V}F_V(X),\\
			Y_V=\mathbb G_m\setminus\{c_O^b\}_O,\qquad
			F_V(X)=c_*X^l\prod_O(1-c_O^b/X)^{q_O}.
		\end{align*}
		Complete $X,R$ to a basis. Their weights under rotation are $0$ and $k/n_V$, respectively, since $(-b\lambda,b)\cdot(a,h)=0$ and $(A,m)\cdot(a,h)=k$. In particular $n_V\mid k$. On the unit fiber the action on $R$ factors through $\mu_k\to\mu_{n_V}$, $\xi\mapsto\xi^{k/n_V}$. The remaining $r-1$ torus coordinates contribute $(\mathbb L-1)^{r-1}$ by the affine bundle relation. On the nonzero locus $R$ is also free, giving the first image in \eqref{ang_classes}.
	\end{proof}

	\subsection{The jet identity}

	Use a symbol $\mathcal W_V$ for the two classes \eqref{ang_classes}. In Section~\ref{denoms} some of these symbols will be expressed in terms of $U_g$ before forming the free module. For a lattice $M$ on the coordinates $J$, a vector $A\in M$, a mass $m>0$ and $\triangleright$ equal to $>$ or $\geq$, set
	\begin{equation}\label{edge_sum}
		E_{\triangleright}(M,A,m;\lambda)
		=(L-1)^{|J|}U_{g_{M\oplus\mathbb Z}(A,m)}
		\sum_{a\in M^\vee\cap\mathbb Z_{>0}^J}\ 
		\sum_{\substack{l\geq1\\ l\,\triangleright\,\lambda a}}
		L^{-|a|-l}T^{Aa+ml}.
	\end{equation}
	For an empty $J$ the outer sum has one term. For $\geq$ we only use $\lambda a>0$.

	\begin{proposition}
		The difference $\Delta_V^\star$ in \eqref{telescope} is the image of $\mathcal D_V$ given below. We include the last line only for $p=0$, in which case $N\in M$.
		\begin{equation}\label{node_formula}
			\begin{aligned}
				\mathcal D_V={}&-E_{\geq}(M,A,m;\lambda)
				+\sum_{C\bmod H_V}E_>(M_C(J),A_C,m_C;\lambda)\\
				&+\mathcal W_V\sum_{\substack{a\in M^\vee\cap\mathbb Z_{>0}^J\\h=\lambda a\in\mathbb Z}}
				 L^{-|a|-h}T^{Na}\\
				&+\mathbf 1_{\{p=0\}}(L-1)^{r-1}U_{g_M(N)}
				\sum_{a\in M^\vee\cap\mathbb Z_{>0}^J}L^{-|a|-\lfloor\lambda a\rfloor}T^{Na}.
			\end{aligned}
		\end{equation}
		For $\mathcal R\ne\emptyset$ the initial term is the image of $E_>(\mathbb Z^{J_o},\gamma,m_{\mathcal R};0)$. If $F=1$, put $I=\operatorname{supp}\gamma$. The entire series is the image of
		\begin{equation}\label{pure}
			(L-1)^{|I|-1}U_{\gcd(\gamma_i:i\in I)}
			\prod_{i\in I}\frac{L^{-1}T^{\gamma_i}}{1-L^{-1}T^{\gamma_i}}.
		\end{equation}
	\end{proposition}

	\begin{proof}
		An active coordinate of order $a_i$ with leading coefficient retained has $2k-a_i$ free coefficients on the lift in Lemma~\ref{mark}. Thus its normalized weight is $L^{-2k}L^{2k-a_i}=L^{-a_i}$. A coordinate of $Y$-order $l$ contributes $L^{-l}$, and inactive coordinates contribute $1$. The old phase in \eqref{local_models} gives the negative term in \eqref{node_formula}. On a matching child set $l=v(y-\kappa_C)$ and $w_C=\operatorname{ac}(y-\kappa_C)$. Let $\widetilde\rho$ be the selected marking on $M_C(J)$, equal to $\rho$ for a zero child. The other children have combined mass $m-m_C$ and order $h$ in each linear factor. Their contribution together with the outside product has exponent $A+(m-m_C)\lambda=A_C$. Thus the phase is a nonzero constant times $\widetilde\rho^{A_C}w_C^{m_C}$, and
		\begin{align*}
			Aa+(m-m_C)h+m_C l=A_Ca+m_C l,\qquad l>h .
		\end{align*}
		For $c_C\ne0$ the new lattice condition already includes $h\in\mathbb Z$. Conversely a marking on $M_C(J)$ recovers the original marking by restriction and fixes $w=c_C\widetilde\rho^\lambda$. The $Y$-jet is then recovered from $y-\kappa_C$ by translation. Thus there is one summand per orbit. For $c_C=0$ the lattice is unchanged and no integrality condition on $h$ is needed. Lemma~\ref{angular} yields the positive edge terms and the term of exact order $h$ without a match.

		When $p=0$ and $vY>h$, one has $b\mid m$, $N\in M$, and the phase is a constant times $\rho^N$. The condition on $Y$ sets exactly $\lfloor h\rfloor$ coefficients to zero, including the possibility $Y=0$ on the truncation. This gives the last line directly. All sums are finite at fixed $k$ by $Na\leq k$ and Lemma~\ref{char}. The initial term and \eqref{pure} follow by summing the independent positive coordinate orders and using the monomial part of Lemma~\ref{angular}.
	\end{proof}

	\section{A common denominator with prescribed multiplicities}\label{denoms}

	\subsection{Elimination of a coordinate at a splitting height}

	Assume there is one nonzero child orbit of individual mass $q$ and there is an $i$ with $A_i=0$, $\lambda_i=1/b$. We allow $p=q$ for the moment. Then $m=p+bq$. Formula \eqref{mass} implies that $\gamma_i$ and every strict ancestor height in direction $i$ vanish. Indeed each ancestor contributes the positive mass of its other children times its height. For $J'=J\setminus\{i\}$ and $M'=M_V(J')$ we have
	\begin{align*}
		M=M'\oplus\mathbb Ze_i,\qquad b\lambda=B'+e_i,\qquad A=A'\in M',\qquad B'\in M'.
	\end{align*}
	Define $g_+=g_{M'\oplus\mathbb Z^2}(A',p,q)$ and $g_-=g_{M'\oplus\mathbb Z}(A',m)$.

	\begin{lemma}
		At every vertex of this type the two angular classes are the images of
		\begin{equation}\label{W_choice}
			\mathcal W_V=(L-1)^r U_{g_+}-(L-1)^{r-1}U_{g_-}.
		\end{equation}
	\end{lemma}

	\begin{proof}
		Write $\rho=(\rho',\rho_i)$ and $c_0=c_O^b$. Set $z=w^b-c_0\rho_i(\rho')^{B'}$. The conditions are $z\neq0$ and $z\neq w^b$, respectively from the phase and from $\rho_i\ne0$. This change has the algebraic inverse $\rho_i=(w^b-z)/(c_0(\rho')^{B'})$. Both terms in $z$ have weight $bh=a_i+B'a'$. The phase becomes $c_*(\rho')^{A'}w^p z^q$ and its restriction to the deleted locus becomes $c_*(\rho')^{A'}w^m$. Apply Lemma~\ref{angular} to both monomials. If there is a choice of $i$, the contents are unchanged, since one removes a direct integral summand on which $A$ is zero.
	\end{proof}

	Let $\mathcal E$ be the free $R_0$-module on the symbols $U_g$ and those $\mathcal W_V$ for which \eqref{W_choice} does not apply, using one representative of each orbit. The two assignments of Section~\ref{jet_tree} define $R_0$-linear maps $\pi^\star:\mathcal E\to\mathcal M^\star$, where $L$ acts by $\mathbb L$. We write $\mathcal F\in\mathcal E[[T]]$ for the series obtained from \eqref{telescope}. Explicitly, for a nonempty tree put
	\begin{align*}
		\mathcal F=E_>(\mathbb Z^{J_o},\gamma,m_{\mathcal R};0)
		+\sum_{V\ {\rm internal}\bmod G}\mathcal D_V,
	\end{align*}
	with \eqref{W_choice} imposed at every applicable vertex. Use \eqref{pure} for an empty tree. Extending the maps coefficientwise, we have
	\begin{align*}
		\pi^\star(\mathcal F)=Z^\star_{f,0}(T)
	\end{align*}
	by \eqref{node_formula} and \eqref{W_choice}. The following identity holds already in $\mathcal E[[T]]$.

	\begin{proposition}\label{translate}
		With the above hypotheses, for each $a'\in (M')^\vee\cap\mathbb Z_{>0}^{J'}$ put $s_0=B'a'$. Then $\mathcal D_V$ equals
		\begin{equation}\label{translate_formula}
			\sum_{a'} L^{-|a'|}T^{A'a'}\left(
			\mathcal U(a')-(L-1)^{r-1}U_{g_-}\sum_{l>s_0/b} L^{-l}T^{ml}\right),
		\end{equation}
		where the indices are integral and
		\begin{align*}
			\mathcal U(a')=
			\begin{cases}
				(L-1)^r U_{g_+}\displaystyle\sum_{\substack{l>s_0/b\\ v'\geq1}}
				L^{-l-v'}T^{pl+q(s_0+v')}, &p>0,\\[4pt]
				(L-1)^{r-1}U_{g_+}\displaystyle\sum_{v'\geq1}
				L^{-\lfloor s_0/b\rfloor-v'}T^{q(s_0+v')},&p=0.
			\end{cases}
		\end{align*}
	\end{proposition}

	\begin{proof}
		Write $x'=(x_j)_{j\in J'}$ and $c_0=c_O^b$ for the unique nonzero orbit $O$. The factors that change are $Y^m$ and $Y^p(Y^b-c_0 x_i(x')^{B'})^q$. When $b\,vY\leq s_0$ they have equal initial terms. For $b\,vY>s_0$ the translation $x_i\mapsto x_i-Y^b/(c_0(x')^{B'})$ has positive order. It accounts for the disappearance of $i$ in \eqref{translate_formula}. We verify the equality coefficient by coefficient in the free module.

		Suppress $L^{-|a'|}T^{A'a'}$. For $l=vY$ write $B_l=bl-s_0$. In the negative term $1\leq a_i\leq B_l$. If $B_l\geq1$, its contribution is
		\begin{align*}
			-(L-1)^r U_{g_-} L^{-l}T^{ml}\sum_{a_i=1}^{B_l}L^{-a_i}
			=-(L-1)^{r-1} U_{g_-} L^{-l}(1-L^{-B_l})T^{ml}.
		\end{align*}
		The second summand in \eqref{W_choice} at $a_i=B_l$ cancels the correction with $L^{-B_l}$. No such terms occur if $B_l<1$. This gives exactly the negative sum in \eqref{translate_formula}.

		For the positive terms let $v'\geq1$ denote the translated order. The following cases exhaust the indices with $B_l\geq1$.
		\begin{enumerate}
			\item If $v'<B_l$, set $a_i=v'$. Then $l>(s_0+v')/b$. For $p>0$ this is the zero child with exponent $A'+q(B'+e_i)$ and mass $p$. The content is $g_+$, since the coefficient of $e_i$ is $q$ and one can subtract $qB'$. For $p=0$ the last line of \eqref{node_formula} accounts for all $Y$ with $vY>(s_0+v')/b$ at once, giving $L^{-\lfloor(s_0+v')/b\rfloor}$ in $Y$. Its content is $g_M(N)=g_+$ since $N=A'+qB'+qe_i$.
			\item If $v'=B_l$, use the first summand of \eqref{W_choice} at $a_i=B_l$. Its exponents are $l+v'$ and $ml=pl+q(s_0+v')$.
			\item If $v'>B_l\geq1$, set $a_i=B_l$ and $l_C=l+v'-B_l$. Then $h=l$, $l_C>h$. Conversely, on a matching nonzero child $b\mid s_0+a_i$, so these formulas recover $l$ and $v'$ uniquely. Since $e_i=b\lambda-B'$, its lattice is $M'\oplus\mathbb Z\lambda$. Its content is that of $(A',m-q,q)$, equal to $g_+$ because $m-q=p+(b-1)q$. Finally
			\begin{align*}
				a_i+l_C=l+v',\qquad
				(m-q)l+q l_C=pl+q(s_0+v').
			\end{align*}
		\end{enumerate}
		For $p>0$ this gives the claimed sum. For $p=0$ fix $v'$ and put $a_0=\lfloor s_0/b\rfloor$, $a_1=\lfloor(s_0+v')/b\rfloor$. The last two cases have $a_0<l\leq a_1$. Combining them with the first case gives
		\begin{align*}
			(L-1)\sum_{l=a_0+1}^{a_1}L^{-l}+L^{-a_1}=L^{-a_0}.
		\end{align*}
		This is the second formula. The relation $A'a'+ms_0/b=N_{J'}a'$ bounds $a'$ at fixed $T$-degree, so all regroupings used here are finite in each coefficient.
	\end{proof}

	\subsection{Geometric series and adjacent heights}

	For an edge of mass $m$ with two finite endpoints, the sums at both ends contain $1-L^{-1}T^m$ in their denominators. To compare their numerators at $L=T^m$, we first sum the orders in each residue class modulo $D$.

	\begin{lemma}\label{boxes}
		For $\ell_>(a)=\lfloor\lambda a\rfloor+1$ and $\ell_{\geq}(a)=\lceil\lambda a\rceil$ the sum \eqref{edge_sum} is
		\begin{equation}\label{box_formula}
			\frac{(L-1)^{|J|}U_{g_{M\oplus\mathbb Z}(A,m)}}{1-L^{-1}T^m}
			\frac{\displaystyle\sum_{a\in M^\vee\cap\{1,\ldots,D\}^J}
			 L^{-|a|-\ell_{\triangleright}(a)}T^{Aa+m\ell_{\triangleright}(a)}}
			{\displaystyle\prod_{i\in J}(1-L^{-D(1+\lambda_i)}T^{D(A_i+m\lambda_i)})}.
		\end{equation}
		The last two sums of \eqref{node_formula} need only the factors indexed by $J$ at $N=A+m\lambda$. In \eqref{translate_formula} only the indices in $J'$ are needed, together with factors $1-L^{-1}T^a$ for $a=m,q$ and, if positive, $a=p$.
	\end{lemma}

	\begin{proof}
		Summing in $l$ starts at $\ell_{\triangleright}(a)$ and has ratio $L^{-1}T^m$. Each $De_i$ belongs to $M^\vee$, and $\ell_{\triangleright}(a+De_i)-\ell_{\triangleright}(a)=D\lambda_i$. Thus each allowed residue class gives the indicated product of independent geometric sums. The integrality of $h$ and its fractional part are constant on each class. For a child use $A_C+m_C\lambda=N$. In \eqref{translate_formula} sum first in $l,v'$. The exponents in direction $i'\in J'$ change by $D(1+B'_{i'}/b)$ and $D(A'_{i'}+mB'_{i'}/b)$, as asserted.
	\end{proof}

	Call $u/v$ the slope of a factor $1-L^{-u}T^v$ with $u,v>0$. At a fixed internal $V$ put $J_-=J_{P(V)}$, $J_+=J_V$, $\lambda_-=\lambda_{P(V)}$, $\lambda_+=\lambda_V$, $M_\pm=M_V(J_\pm)$. The edge entering $V$ gives the pair
	\begin{equation}\label{edge_pair}
		E_>(M_-,A,m;\lambda_-)-E_{\geq}(M_+,A,m;\lambda_+).
	\end{equation}
	Here the incoming term at the root is the initial term of \eqref{telescope}. Every incoming term occurs once, since the orbits of children above a fixed parent orbit correspond to the stabilizer orbits of the children of a representative.

	\begin{lemma}\label{merge}
		If $\lambda_{+,i}=\lambda_{-,i}$ on $I=I_V$, the expression \eqref{edge_pair} admits a denominator with at most $|I|$ factors of slope $1/m$.
	\end{lemma}

	\begin{proof}
		Write $P_m=1-L^{-1}T^m$ and $d_i^\pm=1-L^{-D(1+\lambda_{\pm,i})}T^{D(A_i+m\lambda_{\pm,i})}$. Since $A_i=m$ on $I$, one has $I\subseteq J_-$ and $d_i^+=d_i^-$ there. By \eqref{lattice}, the two contents in \eqref{box_formula} are equal. Multiply \eqref{edge_pair} by $P_m\prod_{i\in I}d_i^-$. All remaining denominators are nonzero upon putting $L=T^m$. The box numerators and the remaining factors become
		\begin{align*}
			T^{(A-m\boldsymbol 1)a},\qquad 1-T^{D(A_i-m)}\quad(i\notin I),
		\end{align*}
		independently of the heights and the rounding. For each extra coordinate of $J_+\setminus J_-$, $A_i=0$ and its lattice summand is $\mathbb Z$. Its additional contribution is
		\begin{align*}
			(T^m-1)\frac{\sum_{a_i=1}^D T^{-ma_i}}{1-T^{-mD}}=1.
		\end{align*}
		The two specializations agree. On clearing the remaining denominators the difference belongs componentwise to the kernel of
		$\mathbb Z[L,L^{-1},T]\to\mathbb Z[T,T^{-1}]$, $L\mapsto T^m$. This kernel is $(L-T^m)=(P_m)$, as is seen by taking the quotient. Canceling $P_m$ proves the bound.
	\end{proof}

	\begin{proposition}\label{common}
		For each $K\in K_0\mathbb Z_{>0}$ the series
		\begin{equation}\label{formal_delta}
			\Delta_K(L,T)\mathcal F,\qquad
			\Delta_K(L,T)=\prod_{\alpha\in\mathcal A_f}(1-L^{-K\alpha}T^K)^{e_\alpha}
		\end{equation}
		belongs to $\mathcal E[T]$ and has degree at most $Kr_f$. In particular \eqref{main_motivic} holds.
	\end{proposition}

	\begin{proof}
		Fix a slope $\alpha$. Use Proposition~\ref{translate} just at the vertices with $\epsilon_V(\alpha)=1$. There
		\begin{align*}
			\alpha=(b+1)/(p+bq)\ne 1/m,\qquad
			\alpha=1/q\ \Longleftrightarrow\ p=q,\qquad
			\alpha=1/p\ \Longleftrightarrow\ p=q\quad(p>0).
		\end{align*}
		Thus no mass factor there contributes at $\alpha$, and one direction in $S_V(\alpha)$ has been removed. Neither endpoint of an edge of mass $1/\alpha$ has been changed. At an internal vertex of this mass the same-slope indices at either endpoint are exactly $I_V$, since
		\begin{align*}
			m(1+\lambda_{\pm,i})=A_i+m\lambda_{\pm,i}\quad\Longleftrightarrow\quad A_i=m .
		\end{align*}
		If a height increases on $I_V$, Lemma~\ref{boxes} gives at most $|I_V|+1$ factors. Otherwise Lemma~\ref{merge} gives at most $|I_V|=|S_V(\alpha)|$. At a leaf only the incoming term occurs and the count is at most $|I_V|+1$ at its mass slope. The other terms in \eqref{box_formula} and \eqref{node_formula} use just the relevant height directions or the initial coordinate directions. Formula \eqref{pure} covers the empty tree.

		Every period $v$ arising in these expressions divides $K_0$ by \eqref{period}. Replace each factor by the period $K$ factor using
		\begin{align*}
			\frac{1}{1-L^{-u}T^v}
			=\frac{\sum_{j=0}^{K/v-1}L^{-uj}T^{vj}}{1-L^{-Ku/v}T^K}.
		\end{align*}
		For a sum one now takes the maximum exponent at each slope. We have obtained a denominator with exponent at most $e_\alpha$ at the chosen slope for the fixed series $\mathcal F$.

		To make the bounds simultaneous, take one initial denominator and the preceding denominators for each of its slopes. The ring $R_0[T]$ is factorial. Write $P_\alpha=1-L^{-K\alpha}T^K$ for each slope. For $\alpha\ne\beta$ we have
		\begin{align*}
			P_\alpha-L^{K(\beta-\alpha)}P_\beta=1-L^{K(\beta-\alpha)}\neq0 .
		\end{align*}
		A common factor would be independent of $T$ and divide $1$. Hence the reduced denominator of each scalar component divides the greatest common divisor of the chosen denominators, which divides $\Delta_K(L,T)$ in \eqref{formal_delta}. This argument takes place entirely before applying either realization.

		Finally, each box numerator has $T$-degree bounded by the degree of its displayed denominator. Indeed $a_i\leq D$ and $\ell_{\triangleright}(a)\leq\lambda a+1$ give
		\begin{align*}
			Aa+m\ell_{\triangleright}(a)\leq \sum_{i\in J}D(A_i+m\lambda_i)+m,\qquad
			Na\leq\sum_{i\in J} DN_i .
		\end{align*}
		The same degree bound is immediate in \eqref{pure}. Thus every component of the initial sum is regular at $T=\infty$ over $\mathbb Q(L)$. Multiplication by the denominator of degree $Kr_f$ proves the degree claim. Applying the coefficientwise maps $\pi^\star$ gives
		\begin{align*}
			\pi^\star\big(\Delta_K(L,T)\mathcal F\big)
			=\Delta_K(T)\,\pi^\star(\mathcal F)
			=\Delta_K(T) Z^\star_{f,0}(T).
		\end{align*}
		The first equality uses only $R_0$-linearity. Hence both series satisfy \eqref{main_motivic} with the same degree bound.
	\end{proof}

	\section{Bernstein multiplicities at a splitting height}\label{splits}

	Throughout Sections~\ref{splits} and~\ref{edges}, $B(s)\neq0$ is any polynomial satisfying \eqref{BS}. In this section $\alpha$ denotes an arbitrary positive rational number and $\operatorname{ord}_{-\alpha}$ abbreviates $\operatorname{ord}_{s=-\alpha}$. Estimates for $B$ apply in particular to $b_{f,0}$.

	\begin{lemma}\label{normal_B}
		For every $\alpha>0$ one has
		\begin{align*}
			\operatorname{ord}_{-\alpha} B\geq\#\{i:\alpha\gamma_i=1\},\qquad
			\operatorname{ord}_{-1/m_\zeta}B\geq1\quad(\zeta\in\mathcal R).
		\end{align*}
		If $F=1$, then $b_{f,0}(s)=\prod_{\gamma_i>0}\prod_{j=1}^{\gamma_i}(s+j/\gamma_i)$.
	\end{lemma}

	\begin{proof}
		At a nearby point where $f$ is a unit times $\prod_{i=1}^a z_i^{l_i}$, remove the unit as in Section~\ref{prelim}. Write the coefficients of the operator on the left of all derivatives. After division by $f^s$, a term with derivative multi-index $\mu$ has the form
		\begin{align*}
			H_\mu(z,w,s)\prod_{i=1}^a z_i^{l_i-\mu_i}
			\prod_{i=1}^a\prod_{j=0}^{\mu_i-1}(l_i(s+1)-j).
		\end{align*}
		Derivatives in the remaining coordinates $w$ kill the monomial. Taking the constant term in all $z_i$ requires $\mu_i\geq l_i$. Every contribution is divisible by $\prod_{i=1}^a\prod_{j=1}^{l_i}(s+j/l_i)$. Conversely applying $\prod_i\partial_{z_i}^{l_i}$ gives this product times $\prod_i l_i^{l_i}$, proving the monomial formula. For the coordinate bound, set precisely the coordinates with $\alpha\gamma_i=1$ equal to zero, choose the remaining coordinates small and nonzero, and choose $y$ off the finite root set. For a leaf take all base coordinates nonzero and $y=\zeta(x)$. The roots are then distinct as values and $y-\zeta(x)$ is a local coordinate. In both cases the original equation holds there.
	\end{proof}

	\subsection{The angular polynomial after projection}

	Fix a nonempty set $S$ of $r$ base coordinates. Write $x=x_S$, $u=x_{S^c}$ and $x_{\rm all}=(x,u)$, with the original order of the coordinates understood. Choose the branches of $u^{1/D}$ near a general small point $u_0$ with nonzero coordinates. Write $\mathcal O$ for the ring of holomorphic germs there and $\mathbb K$ for its fraction field. With no parameters these are both $\mathbb C$. For $i\in S$ put $x_i=t_i^D$. For a multi-index $\beta$, $[x^\beta]$ means $[t^{D\beta}]$ and is zero at exponents absent from the expansion.

	\begin{proposition}\label{project}
		Let $V$ be internal, $h=\lambda_V|_S\neq0$, $N=N_V|_S$, and choose $\xi\in V$. Let $W$ be the largest ancestor of $V$, including $V$, for which $\lambda_W|_S=h$. Under the substitution $\phi$ defined by $y=\xi+x^hz$, one has
		\begin{equation}\label{project_eq}
			\phi^* f=x^N Q(t,u,z),\quad Q\in\mathcal O[z][[t]],\quad
			P(z,u)=Q(0,u,z)=c(u)\prod_{j=1}^a(z-c_j(u))^{a_j}.
		\end{equation}
		Here $c(u)$ is a unit, the $c_j$ are pairwise distinct on a smaller neighborhood, $a\geq2$, $\sum_j a_j=m_W$, and $N=A_W|_S+m_Wh$.
	\end{proposition}

	\begin{proof}
		For $\eta\ne\xi$ write $\eta-\xi=x^{\delta_\eta}d_\eta(t,u)$ with $\delta_\eta=\lambda(\xi,\eta)|_S$ and $d_\eta(0,u)$ a unit. Put $\delta_\xi=+\infty$. All these vectors are comparable with $h$. The set with $\delta_\eta\geq h$ is $W$, since the next strict ancestor of $W$ has smaller projected height. From $y-\eta$ extract $x^{\min(h,\delta_\eta)}$. At $t=0$ its remaining factor is
		\begin{align*}
			-d_\eta(0,u)\quad(\delta_\eta<h),\qquad
			z-d_\eta(0,u)\quad(\delta_\eta=h),\qquad z\quad(\delta_\eta>h).
		\end{align*}
		The total exponent is $A_W|_S+m_Wh=N$ by \eqref{recur}. Since $h\ne0$, the unit at $t=0$ is independent of $z$ and each fixed $t$-coefficient uses only finitely many powers of $z$. A second child of $V$ gives a nonzero coefficient while $\xi$ gives zero. Group identical root functions and avoid the zero sets of all nonidentical differences to obtain \eqref{project_eq}.
	\end{proof}

	\subsection{A coefficient identity for the Bernstein equation}

	In this section $P=P(z,u)$ denotes the angular polynomial of \eqref{project_eq}. Write $\mathscr R=\mathcal O[s,z,P^{-1}]$. The operators on this ring
	\begin{align*}
		D_z^s=\partial_z+sP_z/P,\qquad D_{u_j}^s=\partial_{u_j}+sP_{u_j}/P
	\end{align*}
	commute, since the mixed second logarithmic derivatives of $P$ agree. We write $(D_u^s)^\kappa=\prod_j(D_{u_j}^s)^{\kappa_j}$. Repeated use of $A\partial_i=\partial_i\circ A-\partial_i(A)$ writes \eqref{BS} in the form
	\begin{equation}\label{ordered}
		B(s)f^s=\sum_{\mu,\kappa,\nu}\partial_x^\mu\partial_u^\kappa\partial_y^\nu
		\big(A_{\mu,\kappa,\nu}(x,u,y,s)f^{s+1}\big),
	\end{equation}
	where $\mu\in\mathbb Z_{\geq0}^{S}$, $\kappa\in\mathbb Z_{\geq0}^{S^c}$ and $\nu\in\mathbb Z_{\geq0}$. The $A_{\mu,\kappa,\nu}$ are holomorphic in $(x,u,y)$ and polynomial in $s$, and only finitely many are nonzero.

	\begin{lemma}\label{coeff_identity}
		For any rational vector $d'$ on the exponent lattice, put
		\begin{align*}
			H(s)&=[x^{d'}](Q/P)^s,\qquad \rho_\mu=\mu+d'-N,\\
			H_{\mu,\kappa}(s)&=[x^{\rho_\mu}](\phi^*A_{\mu,\kappa,0})Q(Q/P)^s .
		\end{align*}
		There exists $\Xi(s)\in\mathscr R$ such that
		\begin{equation}\label{master}
			B(s)H(s)-\sum_{\mu,\kappa:\rho_\mu\geq0}
			\left(\prod_{i\in S}\prod_{j=1}^{\mu_i}(sN_i+h_i+d'_i+j)\right)
			(D_u^s)^\kappa H_{\mu,\kappa}(s)=D_z^s \Xi(s).
		\end{equation}
		This remains valid on a further ramified cover chosen to contain $d'$. In particular no polynomial in $s$ is inverted.
	\end{lemma}

	\begin{proof}
		For $G=H_0 f^s$ with $H_0$ holomorphic up to powers of $f$ in the denominator and polynomial in $s$, define
		\begin{align*}
			B_G=(\phi^*H_0)(Q/P)^s,\qquad
			\mathcal I(G)=x^{sN+h}[B_G]\quad\text{in the coefficientwise quotient by }D_z^s\mathscr R .
		\end{align*}
		Here $[\,\cdot\,]$ denotes the projection of each coefficient to the $\mathcal O[s]$-module $\mathscr R/D_z^s\mathscr R$. We use no multiplication of classes in this quotient. The symbol $x^{sN+h}$ records the shift of exponents, with $x^h$ coming from $dy=x^h dz$ along the fiber. Since $Q/P-1\in(t)$,
		\begin{align*}
			(Q/P)^s=\sum_{j\geq0}\binom{s}{j}\big((Q-P)/P\big)^j
		\end{align*}
		has coefficients in $\mathscr R$, and $Q^{-1}=P^{-1}\sum_{j\geq0}(-(Q-P)/P)^j$. Each term of fixed $t$-degree is a finite sum. Thus $B_G$ belongs to $\mathscr R[[t]][(\prod_i t_i)^{-1}]$. All substitutions are made near $(0,u_0,\xi(0,u_0))$, within the neighborhood of validity of \eqref{ordered}.

		Let $L_i=(Dt_i^{D-1})^{-1}\partial_{t_i}$ at fixed $z,u$, using the enlarged $D$ if necessary. The identities $\phi^*G=x^{sN}P^s B_G$ and $z=x^{-h}(y-\xi)$ give
		\begin{align*}
			B_{\partial_y G}&=x^{-h}D_z^s B_G,\\
			B_{\partial_{u_j}G}&=D_{u_j}^s B_G-x^{-h}(\partial_{u_j}\xi)D_z^s B_G,\\
			B_{\partial_{x_i}G}&=(L_i+sN_i/x_i)B_G-
			\left(x^{-h}L_i\xi+h_i z/x_i\right)D_z^s B_G.
		\end{align*}
		The last summand in the last line equals
		$-D_z^s((x^{-h}L_i\xi+h_i z/x_i)B_G)+(h_i/x_i)B_G$.
		Since $L_i x^{sN+h}=(sN_i+h_i)x^{sN+h}/x_i$, it follows that
		\begin{align*}
			\mathcal I(\partial_yG)=0,\qquad
			\mathcal I(\partial_{u_j}G)=D_{u_j}^s\mathcal I(G),\qquad
			\mathcal I(\partial_{x_i}G)=L_i\mathcal I(G).
		\end{align*}
		These identities hold in the quotient since $[L_i,D_z^s]=[D_{u_j}^s,D_z^s]=0$, and the scalar factors $x^{-h}$ and $x^{-h}\partial_{u_j}\xi$ are independent of $z$. Applying these identities to \eqref{ordered} eliminates every term with $\nu>0$. In the remaining terms $f^{s+1}$ contributes the extra $x^N Q$. For the coefficient at $x^{sN+h+d'}$ the exponent before the $x$-derivatives must be $sN+h+d'+\mu$. Indeed
		\begin{align*}
			L^\mu x^{sN+h+d'+\mu}
			=x^{sN+h+d'}\prod_{i\in S}\prod_{j=1}^{\mu_i}(sN_i+h_i+d'_i+j).
		\end{align*}
		After extracting $x^{sN+h+N}$, the required coefficient has exponent $\rho_\mu=\mu+d'-N$ and vanishes if any component is negative. This gives the left side of \eqref{master} in the quotient. Lifting the zero class to $D_z^s\mathscr R$ gives the asserted $\Xi(s)$.
	\end{proof}

	\subsection{The angular functional and its possible zero}

	For the polynomial $P$ in \eqref{project_eq} write $m'=m_W=\sum_j a_j$. Given $v_j\in\mathcal O[s]$ with $\sum_jv_j=0$, set
	\begin{align*}
		\eta_v=\sum_{j=1}^a v_j\frac{dz}{z-c_j},\qquad
		C_s(H)=\langle H\,dz,\eta_v\rangle_{s\,d_z\log P}
		\quad(H\in\mathscr R)
	\end{align*}
	on the line with the roots and infinity removed. Here $d_z$ holds $u$ fixed. The residues of $s\,d_z\log P$ are $sa_j$ at $c_j$ and $-sm'$ at infinity. For generic $s$ these are nonintegral, so Lemma~\ref{curve} applies and gives $C_s(H)\in\mathbb \Xi(s)$ by its residue formula. We call $C_s$ regular at $-\alpha$ if $C_s(H)\in\mathbb K[s]_{(s+\alpha)}$ for every $H\in\mathscr R$. Orders in $s$ are taken over $\mathbb K$.

	\begin{lemma}\label{functional}
		One can choose $v$ so that $C_s$ is regular at $-\alpha$ on $\mathscr R$, $C_s(D_z^s H)=0$ and
		\begin{equation}\label{C_one}
			C_s(1)=-\frac{\sum_jv_j c_j}{1+m's}\neq0,\qquad
			\epsilon=\operatorname{ord}_{-\alpha}C_s(1)\in\{0,1\}.
		\end{equation}
		If no such choice gives $\epsilon=0$, then
		\begin{equation}\label{obstruction}
			k=m'\alpha\in\mathbb Z,\qquad k\geq a\geq2,\qquad \alpha a_j\neq1\quad(1\leq j\leq a).
		\end{equation}
	\end{lemma}

	\begin{proof}
		First take the $v_j$ independent of $s$. At $z=c_j$ write $P=Cw^{a_j}B_0(w)$ with $w=z-c_j$ and $B_0(0)=1$. If $B_0^s H\,dz=\sum_l b_l w^l d\log w$, the positive primitive is $B_0^{-s}\sum_l b_l w^l/(l+sa_j)$. Since $\eta_v$ has at most a logarithmic pole, only $l\leq0$ enter its residue. At $s=-\alpha$, $l-\alpha a_j<0$. There is no finite contribution when $H=1$ because the first exponent is $1$.

		At infinity put $w=1/z$. Direct expansion gives
		\begin{align*}
			P=c(u)w^{-m'}B_\infty(w),\quad B_\infty(w)=\prod_j(1-c_j w)^{a_j},\qquad
			\eta_v=-\sum_{l\geq1}\Big(\sum_jv_jc_j^l\Big)w^l d\log w .
		\end{align*}
		The denominators of the primitive are $l-m's$, with $l\leq-1$ in contributing terms. For $H=1$ the first term of $B_\infty^s dz$ is $-w^{-1}d\log w$, giving \eqref{C_one}. For arbitrary $H$ there is at most a simple pole, possible only if $k=m'\alpha$ is a positive integer. Take $v_1=1$, $v_2=-1$ and the rest zero. If $k$ is a positive integer multiply this vector by $s+\alpha$. The resulting order in \eqref{C_one} is zero for $k=1$, one for $k\geq2$, and zero in the nonintegral case without rescaling. Vanishing on exact forms follows from Lemma~\ref{curve} at generic $s$ and then by rational continuation.

		For integral $k\geq2$ define
		\begin{align*}
			W_k(z)=\sum_{l=0}^k\big([w^l]B_\infty(w)^\alpha\big)z^{k-l}.
		\end{align*}
		The only possible singular term, with index $-k$, involves
		\begin{align*}
			\operatorname{Res}_{w=0}(w^{-k}B_\infty^\alpha\eta_v)
			=-\sum_j v_j W_k(c_j).
		\end{align*}
		The constant term of $W_k$ drops out because $\sum_j v_j=0$. Write
		\begin{align*}
			b_l^\infty(s)=[w^l]\big(-w^{-1}B_\infty(w)^s H(1/w)\big).
		\end{align*}
		As $-k-m's=-m'(s+\alpha)$, the coefficient of $(s+\alpha)^{-1}$ in $C_s(H)$ is
		\begin{align*}
			\frac{b_{-k}^\infty(-\alpha)}{m'}\sum_j v_j(-\alpha)W_k(c_j).
		\end{align*}
		This formula also holds for $s$-dependent $v_j$. For $H=z^{k-1}$ we have $b_{-k}^\infty(-\alpha)=-1$. Since $1-m'\alpha=1-k\ne0$, the value of $C_s(1)$ at $-\alpha$ is nonzero precisely when $\sum_j v_j(-\alpha)c_j\ne0$. Therefore order zero is attainable precisely when one can solve over $\mathbb K$
		\begin{equation}\label{v_conditions}
			\sum_jv_j=0,\qquad \sum_j v_jW_k(c_j)=0,\qquad \sum_j v_jc_j\neq0 .
		\end{equation}
		For necessity evaluate any regular choice at $s=-\alpha$. For sufficiency clear parameter denominators and use that constant vector in $s$. More explicitly, if the values $w_j=W_k(c_j)$ are equal use the difference of two basis vectors. If three points $(c_i,w_i),(c_j,w_j),(c_l,w_l)$ are noncollinear, use $(v_i,v_j,v_l)=(w_j-w_l,w_l-w_i,w_i-w_j)$. The last sum in \eqref{v_conditions} is then a nonzero determinant.

		If \eqref{v_conditions} has no solution, all $(c_j,w_j)$ are collinear and their second coordinates are not constant. Since the $c_j$ are distinct, there are $A_1\ne0$ and $A_0$ in $\mathbb K$ such that $W_k(c_j)=A_1c_j+A_0$ for all $j$. Set $R_1=W_k-A_1z-A_0$. The function $R_1'-\alpha(P'/P)R_1$ is polynomial since $R_1(c_j)=0$. At infinity $W_k=(P/c)^\alpha+O(z^{-1})$ on the branch starting with $z^k$ and $\alpha P'/P=k/z+O(z^{-2})$. Consequently
		\begin{align*}
			W_k'-\alpha(P'/P)W_k=O(z^{-2}),\quad
			R_1'-\alpha(P'/P)R_1=A_1(k-1)+O(z^{-1}).
		\end{align*}
		The second expression, being polynomial, is $A_1(k-1)$. Hence $R=R_1/(A_1(k-1))$ satisfies
		\begin{align*}
			R'-\alpha(P'/P)R=1,\qquad R(c_j)=0,\qquad (1-\alpha a_j)R'(c_j)=1 .
		\end{align*}
		Its degree is $k$ and it vanishes at $a$ distinct points. This proves \eqref{obstruction}.
	\end{proof}

	\begin{proposition}\label{factor_per_dir}
		Let $S\subseteq S_V(\alpha)$ be nonempty and $h=\lambda_V|_S\ne0$. With the choice in Lemma~\ref{functional},
		\begin{align*}
			\operatorname{ord}_{-\alpha}B\geq |S|-\epsilon.
		\end{align*}
	\end{proposition}

	\begin{proof}
		Take $d'=0$ in Lemma~\ref{coeff_identity}. Then $H=1$ and $\rho_\mu=\mu-N$. Since $N_i>0$, each contributing $\mu_i$ is at least $1$. Apply $C_s$ after all $u$-derivatives have been taken. The $j=1$ factor for direction $i$ is $N_i(s+\alpha)$. Thus
		\begin{align*}
			B(s)C_s(1)=(s+\alpha)^r
			\sum_{\mu,\kappa:\mu\geq N}
			\left(\prod_i N_i\prod_{i}\prod_{j=2}^{\mu_i}(sN_i+h_i+j)\right)
			C_s\big((D_u^s)^\kappa H_{\mu,\kappa}\big).
		\end{align*}
		All the arguments of $C_s$ are in $\mathscr R$ and its values are regular at $-\alpha$. Hence $\operatorname{ord}_{-\alpha}B+\epsilon\geq r$ by \eqref{C_one}. In particular, no derivative has been passed through a parameter dependent functional.
	\end{proof}

	\subsection{Descent of the exceptional configuration}

	\begin{lemma}\label{exception}
		Suppose $S\subseteq S_V(\alpha)$ and $h=\lambda_V|_S\ne0$. If no regular functional in Lemma~\ref{functional} has $\epsilon=0$, then $W=V$ in Proposition~\ref{project} and $\epsilon_V(\alpha)=1$. In particular, the translation of Proposition~\ref{translate} is available at the original vertex.
	\end{lemma}

	\begin{proof}
		Write $m'=m_W$ and $S_+=\{i\in S:h_i>0\}$. By \eqref{obstruction} and $N=A_W|_S+m'h$,
		\begin{equation}\label{k_bound}
			k=m'\alpha=\frac{1+h_i}{h_i+A_{W,i}/m'}\geq a\geq2,\qquad
			h_i+2A_{W,i}/m'\leq1\quad(i\in S_+).
		\end{equation}
		Fix $i\in S_+$. Let $\sigma_i$ multiply $x_i^{1/D}$ by $\exp(2\pi\sqrt{-1}/D)$, fixing the other coordinates. We first show that $\sigma_i W=W$. Otherwise let $e>1$ be its orbit length. The $e$ conjugates are disjoint since intersecting clusters are nested and a proper subcluster has strictly smaller mass. For $\xi\in W$ put $\delta=\lambda(\xi,\sigma_i\xi)$. Its projection is strictly less than $h$ by maximality of $W$. The coefficient at $x_{\rm all}^\delta$ in $\xi-\sigma_i\xi$ is nonzero, so $\delta_i\notin\mathbb Z$. Since $\sigma_i^e\xi\in W$, the same coefficient in $\xi-\sigma_i^e\xi$ is zero. Thus $e\delta_i\in\mathbb Z$, $\delta_i\geq1/e$. For $1\leq j<e$,
		\begin{align*}
			\xi-\sigma_i^j\xi=\sum_{l=0}^{j-1}\sigma_i^l(\xi-\sigma_i\xi)\in(x_{\rm all}^\delta).
		\end{align*}
		The contact of $\xi$ with $\sigma_i^j\xi$ is therefore at least $\delta$ componentwise. By Lemma~\ref{cluster_id}, this contact is constant on $W\times\sigma_i^jW$ for each fixed $j$. Adding the contributions of these $e-1$ clusters gives $A_{W,i}\geq(e-1)m'\delta_i\geq m'/2$, contradicting \eqref{k_bound} because $h_i>0$.

		Recenter at $\bar\zeta_W$ and consider the distinct values of
		\begin{align*}
			\widetilde c_\eta=\left.(\eta-\bar\zeta_W)/x^h\right|_{t=0},\qquad
			\widetilde c_{\sigma_i\eta}=e^{2\pi\sqrt{-1}h_i}\widetilde c_\eta .
		\end{align*}
		This only translates the $a$ projected roots. At least one value is nonzero. Write $h_i=a_i'/b_i'$ in lowest terms with $a_i',b_i'>0$. A nonzero orbit and \eqref{k_bound} imply
		\begin{align*}
			\max(2,b_i')\leq a\leq k\leq1+b_i'/a_i'.
		\end{align*}
		If $b_i'=1$, this forces $a_i'=1$, $k=2$. If $b_i'=2$, then $a_i'\leq2$ and coprimality gives $a_i'=1$. For $b_i'\geq3$, $a_i'\leq b_i'/(b_i'-1)<2$. If $k=b_i'\geq2$, the projected roots are one orbit of size $k$, each of mass $m'/k$, contradicting $\alpha a_j\ne1$. Therefore for every $i\in S_+$
		\begin{align*}
			b_i'=k-1=:b,\qquad h_i=1/b,\qquad A_{W,i}=0,
		\end{align*}
		where the last assertion follows on substituting $k=b+1$ in \eqref{k_bound}.

		We now compare the projected children with the original ones. The coefficient $d_\eta$ of $x_{\rm all}^{\lambda_W}$ in $\eta-\bar\zeta_W$ is constant on each original child and distinct on different children. It transforms by $d_{\sigma_i\eta}=e^{2\pi\sqrt{-1}/b}d_\eta$. Distinct original children give distinct projected values because their differences are $x_{\rm all}^{\lambda_W}$ times units. If $b=1$, $a=2$ and there are already at least two original children. If $b>1$, a nonzero $d_\eta$ gives $b$ children with nonzero projected values, since the term with exponent $\lambda_W|_{S^c}$ persists in each projected coefficient. A further split in any one of these children at the same projected height would split every conjugate and give at least $2b>b+1\geq a$ values. At most one further child can occur, with one projected value. Hence in either case no original child splits again at projected height $h$. If $V\subsetneq W$, two roots in different children of $V$ would give just such a split. Thus $V=W$.

		For $b>1$ the nonzero coefficients constitute a single $b$-element orbit, with at most one zero coefficient. The character image of $H_V$ contains the group of order $b$ just found and preserves this set of $b$ nonzero values, so $b_V=b$. Denote the two masses by $p,q$ as in Definition~\ref{table_def}. If $p=q$, then $m'=(b+1)q$ and $\alpha q=1$, again impossible. For $b=1$ the two children likewise have unequal masses by $\alpha a_j\ne1$. Each is then fixed by $H_V$. In particular the nonzero difference of their coefficients at $x_{\rm all}^{\lambda_V}$ is fixed, forcing $\chi_{\lambda_V}|_{H_V}=1$. Thus $b_V=1$ and our choice of center places the lighter child at zero. Since $A_{V,i}=0$ and $\lambda_{V,i}=1/b_V$ for $i\in S_+$, the second condition of Definition~\ref{table_def} holds as well.
	\end{proof}

	\begin{proposition}\label{split_result}
		For every internal $V$,
		\begin{align*}
			\operatorname{ord}_{-\alpha}B\geq |S_V(\alpha)|-\epsilon_V(\alpha).
		\end{align*}
	\end{proposition}

	\begin{proof}
		Take $S=S_V(\alpha)$. The empty case is immediate. If $h=0$, every ancestor height is zero on $S$, so $N_i=\gamma_i$ there and Lemma~\ref{normal_B} applies. Assume now that $h\ne0$. If $\epsilon_V(\alpha)=0$, Lemma~\ref{exception} ensures that one can take $\epsilon=0$ in Proposition~\ref{factor_per_dir}. If $\epsilon_V(\alpha)=1$, the bound $\epsilon\leq1$ in Lemma~\ref{functional} suffices.
	\end{proof}

	\section{The additional multiplicity between two heights}\label{edges}

	\begin{theorem}\label{edge_theorem}
		Let $V$ be a cluster of mass $m$ and let $S\subseteq I_V$. If $V$ is internal assume $\lambda_{V,i}>\lambda_{P(V),i}$ for at least one $i\in S$. For a leaf allow also $S=\emptyset$. Then
		\begin{align*}
			\operatorname{ord}_{s=-1/m} B(s)\geq |S|+1.
		\end{align*}
	\end{theorem}

	For $S=\emptyset$ the assertion follows from Lemma~\ref{normal_B}. For the rest of the section put $r=|S|\geq1$, $\alpha=1/m$ and $\tau=s+\alpha$. We use $x=x_S$, $u=x_{S^c}$ and $\mathbb K$ as in Section~\ref{splits}. For coefficient extraction we allow exponents in $(mD)^{-1}\mathbb Z^r$, keeping the original $D$ in \eqref{period}. Suppose, towards a contradiction, that
	\begin{equation}\label{contradiction}
		B(s)=b_l\tau^l+O(\tau^{l+1}),\qquad b_l\neq0,\quad l\leq r,\qquad
		\varepsilon=\mathbf 1_{\{l=r\}}.
	\end{equation}

	\subsection{The projected tree and its residues}

	Fix $\zeta_*\in V$, put $y_0(u)=\zeta_*(0,u)$ and retain the roots
	$\mathcal R_0=\{\eta\in\mathcal R:\eta(0,u)=y_0(u)\}$. Put $\delta(\zeta,\eta)=\lambda(\zeta,\eta)|_S$. Two distinct roots have the same value at $x=0$ if and only if $\delta(\zeta,\eta)\ne0$, by the unit difference formula \eqref{roots}. Construct the contact tree on $\mathcal R_0$ using these projected contacts. This merges consecutive equal projected splitting heights, since the equivalence at height $h$ is equality or projected contact strictly larger than $h$. Adjoin a source $o$ of height zero with a single edge to $\mathcal R_0$. Denote the height at a nonleaf $v$ by $\lambda_v$ in this section. We call a vertex finite if it is the source or an internal vertex. Each edge $(v,w)$ with $w$ finite satisfies $\lambda_w>\lambda_v$. Write $\boldsymbol1$ for the all-ones vector on $S$ and index products by $i\in S$.

	Orient each edge $e=(v,w)$ away from $o$ and let $C_e$ be the roots below it. Define
	\begin{align*}
		m_e&=\sum_{\eta\in C_e}m_\eta,\qquad
		A_e=\gamma|_S+\sum_{\eta\notin C_e}m_\eta\delta(\zeta,\eta)\quad(\zeta\in C_e),\\*
		N_v&=A_e+m_e\lambda_v,\qquad D_v=\prod_{i\in S} N_{v,i}\quad(v\text{ finite}),\qquad
		1/D_w=0\quad(w\text{ a leaf}).
	\end{align*}
	Here $N_v$ is computed with any incident edge, using its endpoint height. The equality of the choices follows by applying \eqref{recur} to the projected contacts. In particular, for $e=(v,w)$ with $w$ finite, $N_w-N_v=m_e(\lambda_w-\lambda_v)$. Roots outside $\mathcal R_0$ have zero projected contact with it, so $N_o=\gamma|_S$. The strict increase in the hypothesis, or the absence of an upper height for a leaf, ensures that the edge entering $V$ survives. Indeed contacts inside $V$ are strictly above its projected parent height and those with outside roots are at most that height. If the parent height projects to zero then $V=\mathcal R_0$. Consequently the edge $e_*$ entering this cluster has $A_{e_*}=A_V|_S$. Since $S\subseteq I_V$, we have
	\begin{equation}\label{edge_star}
		C_{e_*}=V,\qquad m_{e_*}=m,\qquad A_{e_*}=m\boldsymbol 1 .
	\end{equation}

	\begin{lemma}\label{finite_coeff}
		For $m\mid m_e$ choose $\zeta\in C_e$, set $Y=y-\zeta$, $d_\eta=\zeta-\eta$ and absorb the nonzero monomial in $u$ into the unit $E$. For $a=-\alpha$ or $1-\alpha$ expand
		\begin{equation}\label{edge_exp}
			\begin{aligned}
				f(x,u,\zeta+Y)^a={}&x^{aA_e}Y^{am_e} E(x,u,\zeta+Y)^a
				\prod_{\eta\notin C_e}(x^{-\delta(\zeta,\eta)}d_\eta)^{am_\eta}\\
				&\cdot\prod_{\eta\notin C_e}(1+Y/d_\eta)^{am_\eta}
				\prod_{\eta\in C_e}(1+d_\eta/Y)^{am_\eta}.
			\end{aligned}
		\end{equation}
		Choose the branches of the unit factors compatibly, so that $f^{1-\alpha}=f f^{-\alpha}$. Let $G$ be holomorphic near $(0,u_0,y_0(u_0))$. For $\rho\in(mD)^{-1}\mathbb Z^S$, only finitely many terms contribute to $[x^\rho Y^{-1}]G f^a$.
	\end{lemma}

	\begin{proof}
		The factors in \eqref{edge_exp} are obtained by extracting $d_\eta$ from outside differences and $Y$ from inside differences. Expand the last two products by the binomial formula. If the respective total degrees chosen are $k,h$ and the holomorphic factors including $G$ give $Y^j$, $j\geq0$, then
		\begin{equation}\label{finite_ineq}
			k+j-h=-1-am_e=:c .
		\end{equation}
		For $w$ finite, outside contacts are at most $\lambda_v$ and inside contacts at least $\lambda_w$. Thus
		\begin{align*}
			\rho-aA_e\geq h\lambda_w-k\lambda_v
			\geq h(\lambda_w-\lambda_v)-c\lambda_v .
		\end{align*}
		One component of $\lambda_w-\lambda_v$ is positive. It bounds $h$, after which \eqref{finite_ineq} bounds $k,j$. For a leaf every nontrivial inside term vanishes and $h=0$. Once these indices are fixed only a coefficient of a power series in nonnegative fractional powers of $x$ remains. There are finitely many contributions at that exponent.
	\end{proof}

	In all extractions written in the variables $x,Y$, we evaluate $y$ at $\zeta+Y$. For $m\nmid m_e$ put $R_e=T_e=0$. Otherwise use \eqref{edge_exp} to define, with $A^0_{\mu,\kappa}=A_{\mu,\kappa,0}(x,u,y,-\alpha)$ from \eqref{ordered},
	\begin{equation}\label{edge_RT}
		\begin{aligned}
			R_e&=[x^{-\boldsymbol1}Y^{-1}] f^{-\alpha},\\
			T_e&=\sum_{\mu\geq\boldsymbol1,\kappa}
			\left(\prod_i(\mu_i-1)!\right)
			\partial_u^\kappa\left([x^{\mu-\boldsymbol1}Y^{-1}] A^0_{\mu,\kappa} f^{1-\alpha}\right).
		\end{aligned}
	\end{equation}
	The derivatives act on the extracted coefficients. If $w$ is a leaf then $T_e=0$, since $(1-\alpha)m_e$ is a nonnegative integer and the expansion for $f^{1-\alpha}$ has no negative $Y$-powers.

	\begin{lemma}\label{end_res}
		At an internal vertex $v\ne o$ choose any root $\xi$ below $v$ and put
		\begin{align*}
			y=\xi+x^{\lambda_v}z,\qquad f=x^{N_v}Q_v,\qquad
			P_v=Q_v(0,u,z)=c_v'(u)\prod_{e\ {\rm outgoing}}(z-c_{v,e})^{m_e}.
		\end{align*}
		Here $c_{v,e}$ is the constant term in $t$ of $(\eta-\xi)/x^{\lambda_v}$ for any $\eta\in C_e$ on an outgoing edge. Roots in the same child have projected contact strictly greater than $\lambda_v$, while roots in different children have contact $\lambda_v$. Thus the value is independent of $\eta$ and distinct for different outgoing edges. Write $\sigma_{v,e}=1$ on outgoing edges and $-1$ on incoming edges. Let $\mathcal R_{v,e}$ mean residue at $c_{v,e}$ for an outgoing edge and minus residue at infinity for the incoming edge. At $o$ put $z=y$, $Q_o=x^{-N_o}f$, $P_o=Q_o(0,u,y)$ and use the residue at $y=y_0(u)$. For $G,a,\rho$ as in Lemma~\ref{finite_coeff}, $m\mid m_e$ and compatible choices of branches, one has
		\begin{equation}\label{endpoint}
			[x^\rho Y^{-1}]Gf^a=
			\mathcal R_{v,e}\left(
			[x^{\rho-aN_v-\lambda_v}]\big(G(x,u,\xi+x^{\lambda_v}z) Q_v^a\big)\,dz\right)
		\end{equation}
		at either finite endpoint, with $\xi=0$ at $o$. In particular the pair $(R_e,T_e)$ is independent of the chosen root in $C_e$ up to a common $m$-th root of unity. At a finite vertex with $D_v=0$ all incident $R_e$ vanish.
	\end{lemma}

	\begin{proof}
		The expression for $P_v$ follows by extracting the contact monomial from each factor as in Proposition~\ref{project}. This computation requires no slope equality. First use $\zeta\in C_e$ as the center. Substitute $Y=x^{\lambda_v}z$ in \eqref{edge_exp}. For an outgoing edge, $d_\eta/x^{\lambda_v}$ has zero constant term for all inside roots and $x^{\lambda_v}/d_\eta$ is regular for outside roots. Thus the expansion, after removing $x^{aN_v}$, lies in $\mathbb K((z))[[t]]$ about the selected finite point $z=0$. For an incoming edge the outside quotients $x^{\lambda_v}/d_\eta$ have zero constant term and the inside quotients $d_\eta/x^{\lambda_v}$ are regular. The expansion is then in $\mathbb K((z^{-1}))[[t]]$. We choose local holomorphic roots of nonzero unit coefficients near the general point $u_0$.

		In either ring the expansion has $m$-th power $Q_v^{ma}$ and prescribed constant coefficient $P_v^a$ in $t$. The latter is locally meromorphic since the order at the endpoint is $\pm am_e\in\mathbb Z$. A series with that constant coefficient and prescribed $m$-th power is unique by recursion, the linear coefficient in the recursion being $m(P_v^a)^{m-1}\ne0$. It equals $P_v^a(Q_v/P_v)^a$. The finiteness proved in Lemma~\ref{finite_coeff} permits the two extractions in either order. Since $dY=x^{\lambda_v}dz$ along the fiber and $[z^{-1}]H=-\operatorname{Res}_\infty(H\,dz)$, the shift of exponent and the two signs in \eqref{endpoint} follow.

		Changing the center translates $z$ by $x^{-\lambda_v}(\xi-\zeta)=B_0(u)+B_+(t,u)$ with $B_+(0,u)=0$. The constant translates the finite residue point. For the remaining translation use
		\begin{align*}
			H(z+B_+)=H(z)+\sum_{j\geq1}\frac{B_+^j}{j!}\partial_z^j H(z),\qquad
			\operatorname{Res}(\partial_z^j H\,dz)=0\quad(j\geq1).
		\end{align*}
		This allows one center at a vertex for every incident edge. At the source the translation from $\zeta$ to $y_0$ works in $\mathbb K((y-y_0))[[t]]$ with $\lambda_o=0$. In this case $P_o$ is a holomorphic germ whose order at $y_0$ equals the mass of the unique outgoing edge, by the definition of $\mathcal R_0$. At a moving point $z=c(u)$, set $w=z-c(u)$. For a meromorphic germ $H$ we have
		\begin{align*}
			\partial_{u_j}\operatorname{Res}_{z=c(u)} H\,dz
			&=\operatorname{Res}_{w=0}\big((\partial_{u_j}H)(w+c(u),u)\\
			&\hspace{17mm}+(\partial_{u_j}c)\,\partial_w H(w+c(u),u)\big)\,dw\\
			&=\operatorname{Res}_{z=c(u)}(\partial_{u_j}H)\,dz.
		\end{align*}
		The second equality uses the zero residue of a derivative. At infinity the local coordinate $1/z$ is independent of $u$. For a fixed vertex the powers $Q_v^{-\alpha}$ and $Q_v^{1-\alpha}=Q_v Q_v^{-\alpha}$ use linked branches. Changing a branch multiplies both by one locally constant $\omega\in\mu_m$. The same factor multiplies all parameter derivatives and hence the pair $(R_e,T_e)$. In particular all choices of the center in $C_e$ may be compared using the same finite endpoint of $e$. Finally at $D_v=0$ some $N_{v,i}=0$. In \eqref{endpoint} for $R_e$ the $i$-th exponent is $-1+\alpha N_{v,i}-\lambda_{v,i}<0$. The series has no such term.
	\end{proof}

	\subsection{The identity at each vertex}

	\begin{proposition}
		Under \eqref{contradiction}, at any finite vertex $v$ with $D_v>0$ one has
		\begin{equation}\label{balance}
			\sum_{e\ni v}\sigma_{v,e}\frac{\overline{R_e}}{m_e}
			\left(\frac{b_lR_e}{D_v}-\varepsilon T_e\right)=0 .
		\end{equation}
		The same identity holds at a leaf with $1/D_v=0$. Conjugates are taken after evaluating the holomorphic germs at a common general $u$.
	\end{proposition}

	\begin{proof}
		\textit{Internal vertices.}
		At $v\ne o$ put $N=N_v$, $h=\lambda_v$, $P=P_v$, $Q=Q_v$ and use Lemma~\ref{coeff_identity} with
		\begin{align*}
			d'=\alpha N-h-\boldsymbol1,\qquad
			\rho_\mu=\mu-\boldsymbol1-(1-\alpha)N-h .
		\end{align*}
		This selects $x^{\tau N-\boldsymbol1}$. Since $0<\alpha\leq1$, the condition $\rho_\mu\geq0$ implies $\mu_i\geq1$. Each product in \eqref{master} has expansion
		\begin{equation}\label{tau_product}
			\prod_i\prod_{j=1}^{\mu_i}(\tau N_i-1+j)
			=\tau^r D_v\prod_i(\mu_i-1)!+O(\tau^{r+1}).
		\end{equation}
		Let $J_v$ be the coefficient of $\tau^l$ on the left of \eqref{master}. Its lower coefficients vanish by \eqref{contradiction}. In particular
		\begin{align*}
			J_v=b_l H(-\alpha)-
			\varepsilon D_v\sum_{\mu,\kappa:\rho_\mu\geq0}
			\left(\prod_i(\mu_i-1)!\right)(D_u^{-\alpha})^\kappa H_{\mu,\kappa}(-\alpha).
		\end{align*}
		To evaluate $R_e$ and $T_e$ in \eqref{edge_RT}, apply Lemma~\ref{end_res} at $v$. For $a=-\alpha$, the exponent in \eqref{endpoint} is $-\boldsymbol1+\alpha N-h=d'$. For $a=1-\alpha$ it is $\mu-\boldsymbol1-(1-\alpha)N-h=\rho_\mu$. Moreover,
		\begin{align*}
			[x^{d'}]Q^{-\alpha}&=P^{-\alpha}H(-\alpha),\\
			[x^{\rho_\mu}](\phi^* A^0_{\mu,\kappa})Q^{1-\alpha}
			&=P^{-\alpha}H_{\mu,\kappa}(-\alpha).
		\end{align*}
		Terms with a negative component in $\rho_\mu$ vanish. Using $P^{-\alpha}D_{u_j}^{-\alpha}H=\partial_{u_j}(P^{-\alpha}H)$ in the chosen local branch gives, for $m\mid m_e$,
		\begin{equation}\label{J_res}
			\mathcal R_{v,e}(P^{-\alpha}J_v\,dz)=b_lR_e-\varepsilon D_v T_e.
		\end{equation}

		\textit{The lower coefficients of the primitive.}
		Write $\Xi(s)=\sum_{j\geq0}\Xi_j\tau^j$ in \eqref{master}, $\Xi_{-1}=0$. This expansion contains no negative powers by Lemma~\ref{coeff_identity}. Using $D_z^s=D_z^{-\alpha}+\tau P_z/P$ and equating coefficients gives
		\begin{align*}
			D_z^{-\alpha}\Xi_j&=-(P_z/P)\Xi_{j-1}\quad(0\leq j<l),\\
			J_v&=D_z^{-\alpha}\Xi_l+(P_z/P)\Xi_{l-1}.
		\end{align*}
		If $P$ does not have a polynomial $m$-th root up to a scalar, the rational kernel of $D_z^{-\alpha}$ is zero. Indeed a nonzero solution $H$ would satisfy $\partial_z(H^m/P)=0$, forcing every root multiplicity of $P$ to be divisible by $m$. In this case all $\Xi_j$, $j<l$, vanish. In the other case choose a polynomial branch $P^{1/m}$ locally in $u$. If the first nonzero $\Xi_j$ occurred at $j<l-1$, it would equal $cP^{1/m}$ with $c\ne0$ independent of $z$. The next equation would give
		\begin{align*}
			d_z(P^{-1/m}\Xi_{j+1})=-c\,d_z\log P .
		\end{align*}
		At each finite root the left side has zero residue and the right side has residue $-c$ times its positive multiplicity. This is impossible. Hence $\Xi_{l-1}=c_vP^{1/m}$ with $c_v$ independent of $z$ whenever a polynomial branch exists. Substitution gives
		\begin{align*}
			P^{-\alpha}J_v\,dz=d_z(P^{-\alpha}\Xi_l)+c_v\,d_z\log P,
		\end{align*}
		with $c_v=0$ if $l=0$ or there is no polynomial branch. In the latter case the formula is used only near the single-valued endpoints.

		When $c_v=0$, the right side of \eqref{J_res} vanishes for every edge with $m\mid m_e$ because the residue of the exact differential is zero. The other edges have $R_e=T_e=0$. This proves \eqref{balance} when $c_v=0$. When $c_v\ne0$, all outgoing masses, and hence their sum, the incoming mass, are divisible by $m$. Use one polynomial branch at $v$. The signed residue of $d_z\log P$ is $m_e$ also on the incoming edge, since $\operatorname{Res}_\infty d_z\log P=-\deg P$. Thus
		\begin{align*}
			b_lR_e-\varepsilon D_vT_e=c_v m_e,\qquad
			\sum_{e\ni v}\sigma_{v,e}R_e=0 .
		\end{align*}
		The second equality is the residue theorem for the rational form $P^{-\alpha}H(-\alpha)\,dz$, whose poles lie among the roots and infinity. Multiply the first equality by $\sigma_{v,e}\overline{R_e}/(D_vm_e)$ and sum. The right side is
		\begin{align*}
			\frac{c_v}{D_v}\overline{\sum_{e\ni v}\sigma_{v,e}R_e}=0,
		\end{align*}
		which proves \eqref{balance}. Each summand is independent of the branch, since $|\omega R_e|^2=|R_e|^2$ and $\overline{\omega R_e}\,\omega T_e=\overline{R_e}T_e$ for $\omega\in\mu_m$. We may therefore use different compatible branches at different vertices.

		\textit{Source and leaves.}
		At $o$ the coordinate $y$ is unchanged. On a punctured neighborhood of $y_0(u)$ expand $f=x^{N_o}P_o(Q_o/P_o)$, choosing a local branch for the powers of $P_o$. Apply \eqref{ordered} directly, keeping all $y$-derivatives. A term of $\partial_x^\mu$ can contribute to $x^{\tau N_o-\boldsymbol1}$ only from the exponent $\tau N_o-\boldsymbol1+\mu$. The shift after removing $x^{(s+1)N_o}$ is therefore
		\begin{align*}
			\tau N_o-\boldsymbol1+\mu-(s+1)N_o
			=\mu-\boldsymbol1-(1-\alpha)N_o\geq0 .
		\end{align*}
		Thus $\mu_i\geq1$ for $i\in S$ and \eqref{tau_product} applies with $v=o$. The remaining factors are regular in $\tau$ on a simply connected sector at $y_0(u)$. Taking the coefficient of $\tau^l$ gives
		\begin{align*}
			b_l[x^{-\boldsymbol1}]f^{-\alpha}
			={}&\varepsilon D_o\sum_{\mu\geq\boldsymbol1,\kappa,\nu}
			\left(\prod_i(\mu_i-1)!\right)\\
			&\hspace{6mm}\cdot\partial_u^\kappa\partial_y^\nu
			[x^{\mu-\boldsymbol1}]
			\big(A_{\mu,\kappa,\nu}(x,u,y,-\alpha)f^{1-\alpha}\big).
		\end{align*}
		If $m$ divides the unique outgoing mass, both powers of $P_o$ at $\tau=0$ are meromorphic near $y_0(u)$. Take the residue there after multiplying by $dy$. Every term with $\nu>0$ is a derivative of a meromorphic germ and has zero residue. Lemma~\ref{end_res} yields $b_lR_e=\varepsilon D_oT_e$. Otherwise the two edge quantities are zero by definition. At a leaf the assertion follows from $T_e=0$ and $1/D_v=0$.
	\end{proof}

	\begin{proof}[Proof of Theorem~\ref{edge_theorem}]
		By Lemma~\ref{end_res}, edges incident to a finite vertex with $D_v=0$ have $R_e=0$ and may be removed from every sum. Sum \eqref{balance} over the other vertices, including leaves. The coefficients of $\overline{R_e}T_e$ at the two ends are opposite. Hence
		\begin{align*}
			b_l\sum_{\substack{e=(v,w)\\D_v>0}}
			\frac{|R_e|^2}{m_e}\left(\frac1{D_v}-\frac1{D_w}\right)=0 .
		\end{align*}
		If $w$ is finite, $N_w-N_v=m_e(\lambda_w-\lambda_v)$ is nonnegative and nonzero. Since every entry of $N_v$ is positive, $D_w>D_v$. At a leaf $1/D_w=0$. All weights are therefore positive. For $e_*=(v,w)$, \eqref{edge_star} gives $N_v=m(\boldsymbol1+\lambda_v)$ and $D_v>0$. For $a=-1/m$ we have $aA_{e_*}=-\boldsymbol1$ and $am_{e_*}=-1$. In \eqref{finite_ineq} this gives $c=0$. The inequality in Lemma~\ref{finite_coeff} at $\rho=-\boldsymbol1$ forces $h=0$, also true for a leaf, and then $k=j=0$. Consequently $R_{e_*}$ is precisely the nonzero product of the constant terms of the units in \eqref{edge_exp}. The sum multiplying $b_l$ is strictly positive, contradicting $b_l\ne0$. It follows that $\operatorname{ord}_{-1/m}B\geq r+1$.
	\end{proof}

	\section{Topological specialization}\label{topological}

	We pass from the naive motivic zeta function to the local topological zeta function. The resolution formula identifies the limit, while the common denominator controls its pole orders.

	\begin{lemma}
		With the notation of \eqref{top_def}, in $\mathcal M^{\mathrm{naive}}[[T]]$ one has
		\begin{equation}\label{resolution_series}
			Z^{\mathrm{naive}}_{f,0}(T)
			=\sum_{\emptyset\neq I\subseteq J}[Y_I](\mathbb L-1)^{|I|}
			\prod_{i\in I}\frac{\mathbb L^{-\nu_i}T^{N_i}}{1-\mathbb L^{-\nu_i}T^{N_i}} .
		\end{equation}
	\end{lemma}

	\begin{proof}
		We give the finite jet argument behind the change of variables formula of Denef and Loeser \cite{Germs_of_arcs_on_singular_varieties} to specify the ring in this equality. Work in the original polynomial coordinates. An arc with $\operatorname{ord}f=k<\infty$ has generic point off $f^{-1}(0)$. It has a unique lift by the isomorphism there and the valuative criterion of properness. If the center of the lift lies in $Y_I$, let $a_i\geq1$ be its order of contact with $E_i$ for $i\in I$. In normal crossing coordinates we have
		\begin{align*}
			k=\sum_{i\in I}N_i a_i,\qquad e=\operatorname{ord}\det d\pi
			=\sum_{i\in I}(\nu_i-1)a_i.
		\end{align*}
		For this $k$ there are finitely many possibilities. Choose $b$ with $b\geq2e$, $b-e\geq k$ for all of them. Let $S_{I,a}$ denote the lifted $b$-jets with these contacts. On a finite stratification use \'etale coordinates compatible with the $E_i$. Formal \'etaleness determines the jet from its center and the coordinate coefficients. An active coordinate has one nonzero leading coefficient and $b-a_i$ free coefficients. Hence
		\begin{align*}
			[S_{I,a}]=[Y_I](\mathbb L-1)^{|I|}\mathbb L^{nb-\sum_{i\in I}a_i}.
		\end{align*}

		We verify that the images of these sets on the base are disjoint and have classes $\mathbb L^{-e}[S_{I,a}]$. Smoothness allows us to extend jets to arcs. Suppose two lifted arcs have images agreeing modulo $t^{b+1}$. At the first arc the inverse Jacobian matrix has entries of order at least $-e$ by the adjugate formula. If the difference from the target image has order $\geq l\geq b+1$, applying the inverse Jacobian to that difference gives a correction of order at least $l-e$. Taylor expansion raises the order of the error to at least $2(l-e)>l$ and preserves the Jacobian order since $l-e>e$. Iteration in formal coordinates gives an arc with the prescribed image agreeing with the first arc through order $b-e$. Uniqueness of the lift identifies it with the second arc. This proves equality of their centers, contacts and $(b-e)$-truncations, since $a_i\leq k\leq b-e$.

		Fix such a truncation and set its higher coefficients to zero in the chosen coordinates. The remaining coefficients enter as $t^{b-e+1}v$ with $v\in(\mathbb C[t]/t^e)^n$. Modulo $t^{b+1}$ only the linear correction $t^{b-e+1}(d\pi)v$ survives since $2(b-e+1)>b$. The elementary divisors $t^{d_i}$ of $d\pi$ over $\mathbb C[[t]]$ satisfy $\sum_i d_i=e$. The kernel dimension modulo $t^e$ is $\sum_i\min(d_i,e)=e$. For $e=0$ there is no correction. Stratifying by nonvanishing minors gives trivial kernels and images on each stratum by elimination. The image with truncation marked maps bijectively to the image without marking, so the piecewise isomorphism argument of Lemma~\ref{mark} applies. This proves the asserted factor $\mathbb L^{-e}$.

		Truncation from order $b$ to $k$ has $n(b-k)$ free coefficients on the base. Therefore
		\begin{align*}
			c_k^{\mathrm{naive}}
			&=\mathbb L^{-nb}\sum_{I,a:\,\sum N_i a_i=k}\mathbb L^{-e}[S_{I,a}]\\*
			&=\sum_{I,a:\,\sum N_i a_i=k}
			[Y_I](\mathbb L-1)^{|I|}\mathbb L^{-\sum\nu_i a_i}.
		\end{align*}
		Summing independently over $a_i\geq1$ proves \eqref{resolution_series}.
	\end{proof}

	We use the specialization $E_c(X;q)=E_c(X;q,1)$ of the compactly supported Hodge--Deligne polynomial. In terms of the Hodge filtration it is
	\begin{align*}
		E_c(X;q)=\sum_{i,j}(-1)^i\dim_{\mathbb C}\operatorname{Gr}^j_F H_c^i(X,\mathbb C)\,q^j .
	\end{align*}
	Strictness for the closed-open exact sequence and the compactly supported K\"unneth isomorphism give additivity and multiplicativity, cf.\ \cite{Motivic_Integration_book}. Since $H_c^2(\mathbb A^1)$ has type $(1,1)$ and all its other compactly supported cohomology vanishes, $E_c(\mathbb L;q)=q$. We have $E_c(X;1)=\chi_c(X)$. Thus $E_c$ extends to $\mathcal M^{\mathrm{naive}}$ with values in $\mathbb Z[q,q^{-1}]$.

	\begin{proof}[Proof of the {\hyperref[main]{Main Theorem}}]
		Proposition~\ref{common} proves \eqref{main_motivic} for every positive multiple $K$ of $K_0$, with the same denominator for both series.

		Fix $\alpha\in\mathcal A_f$ and take $B=b_{f,0}$ in Sections~\ref{splits} and~\ref{edges}. By Lemma~\ref{normal_B} and Proposition~\ref{split_result},
		\begin{align*}
			\operatorname{ord}_{-\alpha} b_{f,0}
			&\geq\#\{i:\alpha\gamma_i=1\},\\*
			\operatorname{ord}_{-\alpha} b_{f,0}
			&\geq |S_V(\alpha)|-\epsilon_V(\alpha)
			\qquad(V\text{ internal}).
		\end{align*}
		For each $V$ in either of the last two rows of Definition~\ref{table_def}, we have $\alpha=1/m_V$. Taking $S=I_V$ in Theorem~\ref{edge_theorem} gives
		\begin{align*}
			\operatorname{ord}_{-\alpha} b_{f,0}\geq |I_V|+1.
		\end{align*}
		Thus $\operatorname{ord}_{-\alpha} b_{f,0}$ is at least the maximum $e_\alpha$ of the applicable entries. The factors $s+\alpha$ are pairwise coprime, so \eqref{main_bern} follows.

		Apply $E_c$ coefficientwise to $Z^{\mathrm{naive}}_{f,0}(T)$ and write $Z(q,T)$ for its image. By \eqref{resolution_series} it is the expansion at $T=0$ of a rational function in $\mathbb Q(q,T)$. Set
		\begin{align*}
			P_K(q,T)&=E_c(P_K^{\mathrm{naive}}(T);q)
			=\sum_{a,b}c_{a,b}q^aT^b\in\mathbb Z[q,q^{-1},T],\\
			\Delta_K(q,T)&=\prod_{\alpha\in\mathcal A_f}
			(1-q^{-K\alpha}T^K)^{e_\alpha}.
		\end{align*}
		All denominators in the resolution formula have constant term $1$ in $T$. Clearing them in the realized identity \eqref{main_motivic} gives an equality of polynomials in $T$. Hence $\Delta_K(q,T)Z(q,T)=P_K(q,T)$ in $\mathbb Q(q,T)$.

		In these rational expressions put $q=e^h$ and $T=e^{-hs}$ and expand in $\mathbb Q(s)((h))$. For $i\in I$,
		\begin{align*}
			(e^h-1)\frac{e^{-h(\nu_i+N_i s)}}{1-e^{-h(\nu_i+N_i s)}}
			=\frac{e^h-1}{e^{h(\nu_i+N_i s)}-1}
			=\frac{1}{\nu_i+N_i s}+O(h).
		\end{align*}
		Since $E_c(Y_I;e^h)=\chi_c(Y_I)+O(h)$, formulas \eqref{resolution_series} and \eqref{top_def} give
		\begin{align*}
			Z(e^h,e^{-hs})
			&=\sum_{\emptyset\neq I\subseteq J}\chi_c(Y_I)
			\prod_{i\in I}\frac{1}{\nu_i+N_i s}+O(h)\\*
			&=Z^{\mathrm{top}}_{f,0}(s)+O(h).
		\end{align*}
		On the other hand, $1-e^{-Kh(s+\alpha)}=Kh(s+\alpha)+O(h^2)$. As $\sum_\alpha e_\alpha=r_f$, we obtain
		\begin{align*}
			\Delta_K(e^h,e^{-hs})&=K^{r_f}h^{r_f}
			\prod_{\alpha\in\mathcal A_f}(s+\alpha)^{e_\alpha}
			+O(h^{r_f+1}),\\*
			P_K(e^h,e^{-hs})&=\sum_{a,b}c_{a,b}e^{h(a-bs)}.
		\end{align*}
		Comparing the coefficients of $h^{r_f}$ in $\Delta_K Z=P_K$ yields
		\begin{align*}
			\Big(\prod_{\alpha\in\mathcal A_f}(s+\alpha)^{e_\alpha}\Big)
			Z^{\mathrm{top}}_{f,0}(s)
			=\frac{1}{K^{r_f}r_f!}\sum_{a,b}c_{a,b}(a-bs)^{r_f}
			\in\mathbb Q[s].
		\end{align*}
		The sum is finite by \eqref{main_motivic}. Multiplying by $b_{f,0}(s)/\prod_{\alpha\in\mathcal A_f}(s+\alpha)^{e_\alpha}$, a polynomial by \eqref{main_bern}, gives the second assertion of \eqref{main_top}.
	\end{proof}

\end{document}